\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[letterpaper,textwidth=6.37in,textheight=9in,headsep=17pt,centering]{geometry}
\usepackage{booktabs,enumitem,array,tabularx,microtype,tikz,needspace}
\DeclareMicrotypeSet[expansion]{manuscript}{encoding={T1,TS1},family={rm*,sf*}}
\UseMicrotypeSet[expansion]{manuscript}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{18364F}
\definecolor{sea}{HTML}{00655F}
\definecolor{steel}{HTML}{405A6C}
\definecolor{brick}{HTML}{9D431B}
\makeatletter
\renewcommand{\@settitle}{\begin{center}\Large\bfseries\color{ink}\@title\par\end{center}}
\renewcommand{\@captionfont}{\normalfont\small}
\renewcommand{\@captionheadfont}{\bfseries}
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.12\baselineskip plus 4pt minus 2pt}{.62\baselineskip}%
  {\normalfont\large\scshape\centering\color{ink}}}
\makeatother
\usepackage[colorlinks,linkcolor=ink,urlcolor=sea,citecolor=sea,bookmarksnumbered,
  pdfdisplaydoctitle,pdftitle={Rooted SLE at a Prescribed Quantum Perimeter},
  pdfauthor={Da Wu},pdfsubject={A local limit on the space of circles and the absolute normalization of natural time},
  pdfkeywords={Liouville quantum gravity, quantum disk, large deviations, conformal welding, SLE}]{hyperref}
\setlist{leftmargin=*,topsep=4pt,itemsep=3pt,parsep=0pt}
\numberwithin{equation}{section}
\newtheoremstyle{result}{9pt plus 2pt minus 2pt}{7pt plus 2pt minus 2pt}
  {\itshape}{}{\color{ink}\bfseries}{.}{.48em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\D}{\mathbb D}\newcommand{\T}{\mathbb T}\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}\newcommand{\Sph}{\widehat{\C}}
\newcommand{\E}{\mathbb E}\newcommand{\PP}{\mathbb P}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\IL}{I^{\mathrm L}}

\newcommand{\kap}{\kappa}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\cH}{\mathcal H}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.15em #1}}
\newcommand{\contentsrow}[2]{\ref{#1}&\hyperref[#1]{#2}&\pageref{#1}\\}

\newcommand{\ol}{\overline}
\newcommand{\one}{\mathbf 1}

\newcommand{\var}{\operatorname{Var}}

\newcommand{\Astar}{A_*}

\newcommand{\nroot}{\mathfrak n}
\newcommand{\pal}{\mathsf P}

\newcommand{\distg}{\operatorname{dist}_g}

\title[Rooted SLE at a Prescribed Quantum Perimeter]{Rooted SLE at a Prescribed Quantum Perimeter}
\author{Da Wu}
\date{29 December 2026}
\begin{document}
\begin{abstract}
We consider a rooted SLE loop separating two points on an independent
Liouville sphere with fixed heavy insertions. Which circle does the
loop approach if we prescribe its quantum perimeter exactly?
At every regular interior length we obtain the conditional Crofton
law, with density proportional to the reciprocal gradient of classical
length along its level set. There are only finitely many exceptional
lengths. A strict convexity identity reduces the maximum to lines
through pairs of marks or anchors. A four-charge sphere exhibits
different limits when a critical length is approached from opposite
sides. At a smooth minimum we express its weight through a single
fluctuation of the undecorated loop. We also obtain a conditional central limit theorem for total area.
The proof averages the rooted measure along rigid motions, choosing
rotations about conical points at contact. Separately, we determine
the small-noise normalization of ordinary Euclidean Minkowski content
and of the chordal one-point Green's function.
\end{abstract}
\maketitle
\begin{center}\small\renewcommand{\arraystretch}{1.09}
\begin{tabular*}{.94\linewidth}{@{}r@{\hspace{1.1em}}l@{\extracolsep{\fill}}r@{}}
\toprule
\multicolumn{2}{@{}l}{\textsc{Contents}}&\textsc{Page}\\ \midrule
\contentsrow{intro}{Introduction and Main Results}
\contentsrow{crofton}{The Rooted Measure and Its Small-Noise Limit}
\contentsrow{palm}{A Loop Through a Content Mark}
\contentsrow{disk}{Calibration by Two Marked Disks}
\contentsrow{control}{Control of the Mean Length Near Circles}
\contentsrow{field}{The Area Variable and the Centered Field}
\contentsrow{regular}{Moving a Line Through a Regular Level}
\contentsrow{limit}{A Local Limit at Exact Length}
\contentsrow{exceptions}{Critical Lengths and Tests of the Argument}
&\hyperref[refs]{References}&\pageref{refs}\\
\bottomrule
\end{tabular*}\end{center}

\section{Introduction and Main Results}\label{intro}
The small-noise limit of a rooted SLE loop ranges over a
two-parameter family of circles. Prescribing one length still
leaves a choice. A large deviation principle (LDP) can force the loop
onto the right level set without deciding how to distribute mass
there. We determine these weights by moving the loop before imposing
the length constraint.

\subsection{The Experiment}
Put the root at $\infty$ and fix two distinct points $A,B\in\C$.
Write $\nroot_\kap$ for Zhan's oriented rooted loop measure
$\mu^1_\infty$ with the normalization of \cite[Theorem 4.1(iv)]{zhan}.
Take its restriction to $A$ on the left and $B$ on the right,
normalized to a probability $P_\kap^{A,B}$. We use the round
sphere with metric $g(w)|\dd w|^2$, $g(w)=4/(1+|w|^2)^2$.
Based Jordan loops carry uniform spherical distance modulo
increasing reparametrization fixing the endpoints.
Throughout, $\kap=\gamma^2\downarrow0$.

Take distinct fixed points $p_j$ on the sphere, possibly including
the root or anchors, and choose
\[
 0<\chi_j<2,\qquad \delta=\sum_j\chi_j-4>0,\qquad
 \Lambda>0,\qquad \Astar=\delta/\Lambda .
\]
Let $X$ be a round-mean-zero Gaussian free field (GFF) with kernel
\[
 G(w,z)=-\log|w-z|-\tfrac14(\log g(w)+\log g(z))+c_0,\qquad
 c_0=\log2-\tfrac12.
\]
Write $S=\sum_j\chi_jG(\cdot,p_j)$ and
$R_\gamma=e^{\kap c_0/2}\int e^S{:}e^{\gamma X}{:}\dd A_g$.
Colons denote Wick ordering. Independently of the loop take the
scaled Liouville field $Y_\gamma=S+\gamma X+t$ with probability
proportional to
\begin{equation}\label{joint}
  \exp\{((\delta-\kap)t-\Lambda e^tR_\gamma)/\kap\}
                 \dd t\,\PP_X(\dd X).
\end{equation}
This is the heavy sphere of \cite[(2.18)]{lrv}, with
$\alpha_j=\chi_j/\gamma$ and cosmological constant $\Lambda/\kap$.
All finite-noise statements are for sufficiently small positive
$\kap<\min(1,\delta)$.

Write $A_\gamma=e^tR_\gamma$ for total area and $\ell_\gamma$
for the common quantum boundary length after cutting. We use
the disk convention $\epsilon^{\kap/4}\exp(U_\epsilon/2)\dd s$
in a flat boundary coordinate with semicircle average of
$U=Y_\gamma\circ f+(2+\kap/2)\log|f'|_g$. Here $f$ goes from
the chart into the sphere and $|f'|_g=\sqrt{g\circ f}|f'|$.
Section~\ref{disk} specifies the equivalent ambient construction.
All marks were fixed before cutting.

The classical field $Y_*=S+v_*+t_*$ uses the unique minimum over
round-mean-zero $v\in H^1(\Sph)$ and $t\in\R$ of
\begin{equation}\label{classical}
  \frac1{4\pi}\int|\nabla_g v|^2\dd A_g-\delta t+
                  \Lambda\int e^{S+v+t}\dd A_g .
\end{equation}
Set $h=e^{Y_*/2}$ and $\rho=h\sqrt g$. For $n_\theta=(\cos\theta,\sin\theta)$,
let $L_{\theta,s}$ denote the line $n_\theta\cdot w=s$, traversed
so that $n_\theta\cdot w>s$ is its left side. It is a circle
on the sphere through the root. Its classical length is
\begin{equation}\label{F}
 F(\theta,s)=\int_{\R}\rho(s n_\theta+u n_\theta^\perp)\dd u .
\end{equation}
Use the open strip
$\mathcal D=\{(\theta,s): n_\theta\cdot B<s<n_\theta\cdot A\}$
on the cylinder $(\R/2\pi\mathbb Z)\times\R$. Its closure consists
of weak separators. Write $[l_-,l_+]=F(\ol{\mathcal D})$.

\subsection{Regular Perimeters}
Let $D_0$ be the set of finite marks and $D=D_0\cup\{A,B\}$.
Only the actual poles constrain the choice of motion.
Call a value $l$ regular if every line of length $l$ in
$\ol{\mathcal D}$ satisfies the following conditions.
\begin{enumerate}[label=(\roman*)]
\item If the line misses $D_0$, then $\nabla_{\theta,s} F\ne0$.
\item If the line contains just one point $q$ of $D_0$, then
$\frac{\dd}{\dd\theta}F(\theta,n_\theta\cdot q)\ne0$
at that angle.
\item The line contains at most one point of $D_0$.
\end{enumerate}
For a bounded continuous test $b$ of based oriented loops, put
\begin{equation}\label{coarea}
 \mathcal C_l(b)=\frac{1}{2|A-B|}
   \int_{\substack{(\theta,s)\in\mathcal D,\ F(\theta,s)=l\\
                    L_{\theta,s}\cap D=\varnothing}}
      \frac{b(L_{\theta,s})}{|\nabla_{\theta,s} F|}
                     \dd\cH^1(\theta,s).
\end{equation}
Both the gradient and the arclength in this formula use the flat
$(\theta,s)$ coordinates. At a cone point the normal derivative
of length need not exist.

\begin{theorem}[Which Circle Is Selected?]\label{main}
The interval $[l_-,l_+]$ is nondegenerate and contained in
$(0,\infty)$. Its nonregular values form a finite set.
For any regular $l\in(l_-,l_+)$ we have $0<\mathcal C_l(1)<\infty$.
The perimeter has a strictly positive continuous density $p_\gamma$
relative to $\dd l$ and a continuous conditional law as specified
in \eqref{kernel}. For every deterministic $l_\gamma\to l$,
\begin{equation}\label{local}
 p_\gamma(l_\gamma)\longrightarrow\mathcal C_l(1),\qquad
 \E[b(\eta)\mid\ell_\gamma=l_\gamma]\longrightarrow
                     \mathcal C_l(b)/\mathcal C_l(1).
\end{equation}
The same conditional limit holds on all Borel sets $B_\gamma$
of positive Lebesgue measure with $\sup_{r\in B_\gamma}|r-l|\to0$.
Their probabilities are asymptotic to $|B_\gamma|\mathcal C_l(1)$.
Globally the length densities converge in $L^1$ to a bounded
density. At exceptional interior levels the only additional
possible mass in any limiting circle law is on finitely many
lines, as in Corollary~\ref{atoms}. At a smooth minimum strictly separating the anchors,
Proposition~\ref{minlaw} and Corollary~\ref{scalar} express its
contribution in terms of a single expectation over loops.
\end{theorem}

\lead{Proof sketch.}
Proposition~\ref{pencil} proves finiteness by differentiating
along rotating lines. Lemma~\ref{good} controls the length measure of typical loops on
all small balls. Lemma~\ref{noise} uses this to control the field
error after division by $\gamma$. At a regular line we choose a
translation or rotation with nonzero length derivative
(Lemma~\ref{flow}). Averaging over this motion preserves the
rooted measure. The density in the area variable then integrates
to one across the moving level, as shown in Lemma~\ref{average}.
This step requires no rate for the approach of the loop to a line.
Proposition~\ref{bounded} and Corollary~\ref{atoms} give the global
and exceptional-level statements.

\lead{Consequence.}
The angular distribution can be computed by quadrature. On a
branch with $F_s\ne0$ the weight in angle is proportional to
$1/|F_s|$ evaluated at the solution of $F(\theta,s)=l$.
Contributions from all such branches are added. A four-charge
example in Proposition~\ref{rectangle} shows that the moving limit
cannot hold at every interior length.

\begin{theorem}[Area at Fixed Length]\label{areathm}
In Theorem~\ref{main}, the conditional pair
\[
            \left(\eta,\frac{A_\gamma-\Astar}{\gamma}\right)
\]
converges to the product of the stated circle law and
$\mathcal N(0,\delta/\Lambda^2)$. The convergence holds also
against a bounded continuous loop test times any fixed polynomial
of the second coordinate, both at exact lengths and on the same
windows. In particular
$\kap^{-1}\var(A_\gamma\mid\ell_\gamma=l_\gamma)\to\delta/\Lambda^2$.
\end{theorem}

\lead{Proof sketch.}
The independent Gamma scale in Lemma~\ref{gamma} provides the
entire conditional density. In the moving-level integral we
retain its centered fluctuation as a test. Its limiting density
is translated by a random amount from the field. Integration
over the motion removes this translation even for a polynomial test.

\lead{Consequence.}
A variance limit averaged over squared lengths in
\cite[Proposition 18]{rooted} becomes a pointwise limit on all
regular interior levels. The conclusion at a critical length
can fail in scalar models, as Section~\ref{exceptions} shows.

\subsection{The Absolute Unit of Time}
Put $d=1+\kap/8$ and $\alpha=2-d$. Use the ordinary Euclidean
Minkowski content $M_\eta$ with the convention
$\lim_{\epsilon\downarrow0}\epsilon^{-\alpha}
|\{w:\dist(w,E)<\epsilon\}|$ on regular subarcs $E$.
There is no factor $1/2$ in this convention. Write
$M_\eta^g=g^{d/2}M_\eta$, with zero mass at the root.
Let $Q_\eta$ be the conditional
mean intrinsic length measure with scaled field $\gamma X$
alone, before any Liouville tilt. Write $c_\kap^{\mathbb H}$
for the constant in the Euclidean distance Green's function
$G_{\mathbb H}(x+iy)=c_\kap^{\mathbb H}y^{d-2}
(\sin\arg(x+iy))^{8/\kap-1}$ from $0$ to $\infty$.

\begin{theorem}[Absolute Normalization]\label{absolute}
For all finite $z$ and $r>0$,
$\nroot_\kap\{\dist(z,\eta)<r\}=r^\alpha$.
In the above units,
\begin{equation}\label{constants}
 \sqrt\kap\,c_\kap^{\mathbb H}\longrightarrow4/\sqrt\pi,\qquad
 Q_\eta=c_\kap M_\eta^g,\qquad c_\kap\longrightarrow\tfrac12 .
\end{equation}
Under $P_\kap^{A,B}$ the loop and $M_\eta^g$ converge jointly to
a line of law $\one_{\mathcal D}\dd\theta\dd s/(2|A-B|)$
and twice its round arclength. The same relation between line
and measure holds in the conditional limits of Theorem~\ref{main}.
\end{theorem}

\lead{Proof sketch.}
The chordal Green estimate and Zhan's content identity give the
exact disk-hitting mass in Lemma~\ref{hit}. The capacity cutoff
then determines the limiting constant in the half-plane.
For the quantum conversion we compute a localized first moment
twice. Under the content bias a loop has two prescribed points,
whereas under ordinary sampling the disk estimates control the
mean length near each line. Lemmas~\ref{palmlim} and \ref{good}
justify the two limits separately.

\lead{Consequence.}
Once the normalized path is known, its total raw time also has a
limit. Corollary~\ref{path} derives the corresponding path LDP under
the sole additional input of a rooted trace LDP. This input
is Theorem~1 of \cite{fixed}.

\subsection{Related Work and Reading Guide}
Zhan \cite[Remark 4.5]{zhan} identifies the invariant measure
of lines at $\kap=0$. Sections~\ref{crofton}--\ref{palm} start
from his positive-$\kap$ measure, the Green estimates of Lawler
and Rezaei \cite{lr} and the chordal and radial LDPs of
Abuzaid and Peltola \cite{ap}. The calculation of the
half-plane Green constant uses no quantum field.
Benoist \cite{ben} relates quantum length and natural time.
Powell and Sep\'ulveda \cite{ps} compute constants for conformal
content in the chordal setting. We use the Euclidean tube
convention \cite[(2.6)]{zhan} throughout.

Hughes \cite{hughes} considers a welding of normalized boundary
chaoses with an electrical thickness term in the trace cost.
Fan and Tu \cite{ft} study a weight-two disk and an unrooted
annulus restriction. These laws differ from the rooted separation
law here. Sections~\ref{disk}--\ref{control} give the local part
of the two-disk argument in \cite{seam,rooted} using the welding
of Ang, Holden and Sun \cite{ahs} and the disk embedding of Ang,
R\'emy and Sun \cite{ars}. Only neighborhoods of circles are
needed. We give proofs here to avoid invoking the full
labelled-loop or boundary LDPs of \cite{fixed,seam}.

Sections~\ref{field}--\ref{limit} may be read first, taking the
typical-loop estimates of Lemma~\ref{good} and the unconditioned
limit of Proposition~\ref{linelaw} as inputs. The area decomposition
already appears in the semiclassical theory \cite{lrv}. The new
question is convergence of densities and conditional laws at
individual lengths. The order of the two limits matters.

\section{The Rooted Measure and Its Small-Noise Limit}\label{crofton}
\subsection{An Exact Hitting Identity}
Use $\alpha=1-\kap/8$. The normalization at infinity is
\begin{equation}\label{palmmeasure}
 \nroot_\kap(\dd\eta) M_\eta(\dd z)
        =\pal_\kap^{\infty\rightleftarrows z}(\dd\eta)\dd^2 z ,
\end{equation}
where the probability on the right is two-sided whole-plane SLE
\cite[(4.4)]{zhan}. In particular the mean content is Lebesgue
measure, and compact plane sets have finite content almost
surely. The traces have zero plane area
by \cite[Theorem 4.1(iv)]{zhan}, so Tonelli and translation
invariance show that a fixed finite point is missed almost
everywhere. We can therefore invert at zero. We still have to
justify the exchange of expectation and the tube limit.

\begin{lemma}[Hitting a Disk]\label{hit}
For this normalization, $\nroot_\kap\{\dist(z,\eta)<r\}=r^\alpha$.
\end{lemma}
\begin{proof}
By \cite[Theorem 4.1(v)]{zhan}, translations and rotations preserve
$\nroot_\kap$, and dilation by $b>0$ pushes it to
$b^{-\alpha}\nroot_\kap$. Thus the hitting mass is a constant
times $r^\alpha$. To determine it, invert by $w\mapsto-1/w$
and stop the loop from zero at logarithmic capacity $a$ in
length units, i.e., at time $\log a$. We use capacity of the
filled hull. The exterior map $\Psi$ of the initial arc is
normalized by $\Psi(z)=az+O(1)$ at infinity. Koebe's quarter
theorem applied to $1/\Psi(1/z)$ puts this arc in $|w|\le4a$.
The same bound holds for the whole filled loop of capacity $a$.
Consequently the loops reaching the cutoff form a finite measure
by \cite[Theorem 4.1(vi)]{zhan}, since capacity is at most diameter.
The cutoff level has zero mass by scaling and local finiteness.

Fix $a<1/16$. In the original plane every loop hitting $|z|\le2$
reaches the cutoff and its initial part avoids that disk.
After the initial part the conditional law is chordal SLE in a
domain $U$ containing $|z|<1/(4a)$ by \cite[(4.3)]{zhan}.
Let its Green function be $G_U$, including the marked endpoints.
For $|z|\le1$ and $r\downarrow0$,
\[
 r^{-\alpha}\PP\{\dist(z,\eta)<r\mid\text{initial part}\}
                          \longrightarrow G_U(z).
\]
Here $\kap$ is fixed. The one-point estimate
\cite[Theorems 2.3--2.4]{lr} gives a bound uniform in these
domains and endpoints. Indeed the conformal radius is bounded
below, and after mapping $z$ to zero the disk estimate has
angular factor at most one. Koebe distortion compares the
small balls uniformly. By \cite[Proposition 2.8]{zhan},
$G_U(z)\dd^2z$ is also the conditional mean content there.
Integrate over $|z|<1$ and the stopped paths, and use bounded
convergence and \eqref{palmmeasure}. The resulting limit is $\pi$,
so the hitting constant equals one.
\end{proof}

\subsection{Concentration With a Capacity Cutoff}
Denote the above cutoff event in the inverted chart by $H_a$.
We will use
\begin{equation}\label{cutmass}
 \nroot_\kap(H_a)=D_\kap a^{-\alpha},\qquad
                   4^{-\alpha}\le D_\kap\le1.
\end{equation}
Indeed the maximum radius of the inverted loop lies between its
capacity and four times its capacity. Apply Lemma~\ref{hit} at
zero and use scaling.

Under normalized restriction to $H_a$, let $e^{i\lambda}$ and
$e^{i(\lambda-x)}$ be the tip and root in the exterior coordinate.
Their law is
\begin{equation}\label{angles}
 \frac{\dd\lambda}{2\pi}\frac{\sin(x/2)}4\dd x,\qquad 0<x<2\pi.
\end{equation}
To recall the calculation from \cite{fixed}, the stopped density
relative to whole-plane $\mathrm{SLE}_\kap(2)$ is proportional
to $|2\sin(x/2)|^{1-8/\kap}$ at fixed capacity
\cite[(4.10), (4.19), (4.28) and proof of Theorem 4.1(vi)]{zhan}.
Under the latter law the stationary angular gap has diffusion
coefficient $\sqrt\kap$ and drift $2\cot(x/2)$
\cite[(3.4)--(3.6)]{zhan}. Its density is proportional to
$\sin(x/2)^{8/\kap}$, by the zero-flux equation. Multiplication
gives \eqref{angles}. The common angle is uniform by rotation.

\begin{proposition}[Local Limit of the Loop Measure]\label{linelaw}
On restriction to hitting $B(0,R)$, $0<R<\infty$, the finite
measures $\nroot_\kap$ converge weakly to
\begin{equation}\label{haar}
  \frac1{4\pi}\one_{\{|s|<R\}}\dd\theta\dd s
\end{equation}
on oriented lines. Outside any fixed neighborhood of the compact
family $|s|\le R$ the restricted mass is at most $Ce^{-c/\kap}$
for some $c>0$. In particular $P_\kap^{A,B}$ tends to the line
law in Theorem~\ref{absolute}.
\end{proposition}
\begin{proof}
Take $4a<1/R$. By the maximum principle,
$|\Psi(z)-az|\le5a$ on the exterior including its boundary.
Indeed the arc is locally connected and the difference is bounded
at infinity. The whole loop in inverted coordinates is within
$10a$ in spherical uniform distance of the remaining exterior chord
scaled by $a$, allowing a pause for the initial part. Pauses are
limits of increasing time changes. Given \eqref{angles}, this chord
is a standard exterior chord from $i$ to $-i$ transformed by
\[
 z\longmapsto a e^{i(\lambda-x/2)}
       \frac{z+b}{1+bz},\qquad
 b=\frac{\cos(x/2)}{1+\sin(x/2)} .
\]
By \cite[Corollary 1.3]{ap} outside every uniform neighborhood of
the standard geodesic the probability is exponentially small in
$1/\kap$. The comparison is uniform in the endpoint parameters.
Indeed the standard geodesic stays away from $\pm1$, so this
display extends continuously on a closed tube about it even at
$b=\pm1$, with constant limiting maps. Inversion is a spherical
isometry.

Each image geodesic completes to a generalized circle by an arc
inside $|z|\le a$. Start on this missing arc and translate that
starting point to zero. The additional spherical distance is at
most $6a$ by matching the extra portions to endpoint pauses.
The same construction works for a line. Choose $a$ sufficiently
small before sending $\kap$ to zero. A loop hitting the indicated
disk has spherical diameter bounded below since it contains
infinity. The nearby circles can thus be confined to a compact
family. Letting the error decrease restricts any limiting circle
to $|s|\le R$. More explicitly, if arbitrarily close based
circles still missed a given neighborhood of this family, a
subsequence of these nondegenerate circles would converge to a
circle meeting the closed disk, a contradiction. This gives the
exponential assertion using \eqref{cutmass}.

Along any sequence tending to zero, compact approximation now
gives weakly convergent subsequences of the finite restrictions.
One can project to successively finer finite nets of the compact
families with a distance error tending to zero in probability.
Use a diagonal subsequence for positive integer $R$.
The distribution of the minimum distance to zero on each restriction
is given by Lemma~\ref{hit}, with cumulative mass $r^\alpha$
for $0<r<R$. The minimum is continuous near the limiting lines.
Thus no limit charges $|s|=r$ for any $r$, including the outer
boundary. The limits are consistent.

The resulting locally finite measure on lines is invariant under
translations and rotations. To pass an isometry to the limit use
a larger disk containing both relevant disks, and continuous
cutoffs in minimum distance. Equivalently extend continuous tests
on a compact set of lines to bounded continuous loop tests and
localize by such cutoffs. Rotation invariance makes the measure
a product of uniform angle and an offset measure. Translation
by a fixed vector $v$ shifts the offset by $n_\theta\cdot v$.
Using a countable dense set of vectors and continuity of translations
on compactly supported tests makes the offset measure translation
invariant. Lemma~\ref{hit} fixes its mass on $(-R,R)$ to $R$.
This proves \eqref{haar}. Separation forces a hit on $[A,B]$.
The lines through an anchor have zero mass. The limiting mass with
the prescribed orientation is $|A-B|/(2\pi)$, by integration
of $(n_\theta\cdot(A-B))_+$. Normalizing gives the claim.
\end{proof}

\subsection{Computing the Half-Plane Constant}
On a line with $s\ne0$ the inverted circle has radius
$1/(2|s|)$ and the same capacity. The event $H_1$ is contained
in hitting the unit disk up to a null boundary. Capacity converges
at these circles under the loop topology. Indeed uniform convergence
away from the inversion pole becomes planar uniform convergence.
A nearby filled loop contains the concentric disk of radius
reduced by the uniform error and lies in the corresponding enlarged
disk, by winding number. Monotonicity of capacity proves the assertion.
By \eqref{haar},
\begin{equation}\label{Dlim}
 D_\kap\longrightarrow \frac12 .
\end{equation}

In the proof of Lemma~\ref{hit} take the target at zero.
The conditional remaining domain has conformal radius $1/a$ at
zero since the uniformizing map into it is $-1/\Psi(1/z)$.
Mapping to the half-plane, the ratio of derivative modulus to
imaginary part at the target is $2a$. The sine factor is
$\sin(x/2)$. The integrated Green identity at zero follows
directly from the hitting formula by taking $r\downarrow0$,
with the same domination as in that lemma. Hence
\begin{equation}\label{green}
 1=D_\kap\, 2^\alpha c_\kap^{\mathbb H}\frac14
                \int_0^{2\pi}\sin(x/2)^{8/\kap}\dd x .
\end{equation}
The last integral equals
$2\sqrt\pi\,\Gamma(4/\kap+1/2)/\Gamma(4/\kap+1)$,
asymptotic to $\sqrt{\pi\kap}$. This proves the first limit
in \eqref{constants}. As a check, integration of
$G_{\mathbb H}(x+i)$ over $x$ gives
$c_\kap^{\mathbb H}\int_\R(1+x^2)^{-(8/\kap-1)/2}\dd x\to2$.

\section{A Loop Through a Content Mark}\label{palm}
For the conversion to quantum length it is important to control
content-biased loops. The following argument uses no quantum input.

\begin{lemma}[Two Prescribed Points]\label{palmlim}
For fixed $z\in\C$ the law $\pal_\kap^{\infty\rightleftarrows z}$
converges to a uniformly oriented line through $z$.
\end{lemma}
\begin{proof}
Translate $z$ to zero and invert. The first arm goes from zero
to infinity by whole-plane $\mathrm{SLE}_\kap(2)$. At the
capacity cutoff $a$, the gap now has the stationary density
proportional to $\sin(x/2)^{8/\kap}$, so $x\to\pi$ in probability.
The remaining path is a two-sided radial SLE through infinity
in exterior coordinates by \cite[\S2.2, pp.\ 9--10]{zhan}.
Inverting the exterior disk, each arm to its center has marginal
radial $\mathrm{SLE}_\kap(2)$ with the other endpoint as force point,
by the same reference. Only the two marginal estimates are needed.

We justify convergence of these arms up to the center when
$x_\kap\to\pi$. Use radial time with conformal radius $e^{-t}$.
Under ordinary radial SLE the gap satisfies
$\dd X_t=\sqrt\kap\dd B_t+\cot(X_t/2)\dd t$.
Changing the driving drift by $\cot(X_t/2)$ produces force two.
For $f(x)=\sin(x/2)^{2/\kap}$, It\^o's formula gives the density
at time $t$
\begin{equation}\label{radial}
 \frac{f(X_t)}{f(x_\kap)}
 \exp\left\{\frac t4-
       \left(\frac{3}{2\kap}-\frac14\right)
                  \int_0^t\cot^2(X_v/2)\dd v\right\}
 \ \le\ \frac{e^{t/4}}{f(x_\kap)} .
\end{equation}
Indeed $\kap f'/f=\cot(x/2)$ and the generator applied to $f$,
divided by $f$, is $-1/4+(3/(2\kap)-1/4)\cot^2(x/2)$.
Localize away from the endpoints. The gap diffusions with drifts
$\cot$ and $2\cot$ do not hit them for $\kap<4$ by their scale
densities proportional to $\sin(x/2)^{-4/\kap}$ and
$\sin(x/2)^{-8/\kap}$. This gives the density on each finite horizon.

At fixed horizon $\kap\log f(x_\kap)^{-1}\to0$, so
\cite[Theorem 1.2]{ap} gives convergence to the radius there.
Here we rotate the starting point to 1 and use the capacity
parametrization. To control all later times, the radial bound
in the proof of \cite[Theorem 4.6, p.\ 37]{ap} gives, under
ordinary radial SLE, a return probability at most
\[
 C\exp\{(C_0-(8-\kap)(m-n)/2)/\kap\}
\]
for reaching radius $e^{-n}$ after entering radius $e^{-m}$,
for integers $m>n$. By time $m$ the path has come within $e^{-m}$
of the origin since distance to the boundary is at most conformal
radius. Apply \eqref{radial} at $m+1$ to a return during
$[m,m+1]$ and sum over $m\ge M$. For $M$ large relative to $n$
the sum tends to zero. This proves convergence of the full arm,
including for arbitrary sequences of gaps tending to $\pi$,
and hence for the random gaps by subsequential coupling.

The two limiting radii form a diameter. Inverting back to exterior
coordinates and scaling by $a$ gives two opposite rays joined
through infinity. The initial part and the exterior map cost at
most $10a$ as in Proposition~\ref{linelaw}. The gap between the
rays can be filled at the starting and ending point at a further
cost at most $2a$. The common direction is uniform. Send $a$
to zero and undo both coordinate changes.
\end{proof}

\section{Calibration by Two Marked Disks}\label{disk}
We give the needed local estimates in detail. The principal issue
is to identify the unit of boundary length without assuming any
estimate on the small-$\kap$ welding constants.

\subsection{The Ambient and Intrinsic Measures}
For an independent round GFF $X$ let $\lambda_\eta^0$ be the common
length pushed from the disks with scaled ambient field $\gamma X$.
For $\nroot_\kap$-almost every loop,
\begin{equation}\label{ambient}
 \lambda_\eta^0(\dd w)={:}e^{\gamma X(w)/2}{:}\, Q_\eta(\dd w),
 \qquad Q_\eta=\E_X\lambda_\eta^0=c_\kap g^{d/2}M_\eta ,
\end{equation}
with $0<c_\kap<\infty$ deterministic. In particular for a smooth
conformal automorphism $T$ fixing the root, with round length
derivative $j_T=|T'|\sqrt{(g\circ T)/g}$,
\begin{equation}\label{move}
             Q_{T\eta}=T_*(j_T^d Q_\eta).
\end{equation}
Use the right side of \eqref{ambient} to fix the measure version.

Here are details on the change of gauge and root. For the unrooted
loop the ambient chaos formula up to a deterministic unit and
finite content energy of every order below $d$ are given in
\cite[Lemma 3.6 and the construction before Lemma 3.7]{ahs},
using \cite[\S3.2]{ben}. Mark with ordinary content and use
\cite[(4.6)]{zhan} to pass to almost every root. This step leaves
the independent Gaussian law unchanged. A rotation of the round
sphere takes a root of full validity to any fixed one by
\cite[Lemma 2.6 and Theorem 4.1]{zhan}. The statement concerns
the measure on the unmarked trace before choosing a basepoint.
The plane GFF and the round GFF differ by a random additive
constant under recentering. This multiplies both sides by the
same factor. Including the round metric, the ambient approximation
on a compact plane chart is proportional to
\[
 r^{\kap/8}e^{\gamma X_r(w)/2}g(w)^{(2+\kap/2)/4}M_\eta(\dd w)
\]
with planar circle average $X_r$. Its variance before multiplication
by $\gamma/2$ is $\log(1/r)-\frac12\log g(w)+c_0+o(1)$.
Wick ordering leaves $g^{(2+\kap/2)/4-\kap/16}=g^{d/2}$
and a scalar. Mixed second moments of the Wick factors are bounded
by $C|w-z|^{-\kap/4}$ in the chart. To see this, at distances
comparable to the larger averaging radius or smaller, integrate
the logarithmic singularity over the larger circle, which puts
mass at most $Cs$ in balls of relative radius $s$. At larger
distances use distance comparison. The same proof works for smooth
chart changes. Finite content energy and off-diagonal convergence
therefore give the $L^2$ limit and compatibility of charts.
This proves \eqref{ambient} and content covariance gives \eqref{move}.
Here and below, length translations by a continuous deterministic
function multiply the measure by the exponential of half that
function in scaled units. Logarithmic poles can first be excluded
by small balls and then included by monotone exhaustion, assigning
them zero mass.

\subsection{A Localized Moment}
Fix two auxiliary centers $p,q$ in opposite components and use
$P_\kap^{p,q}$. It suffices to take the center coordinates finite.
Denote by $f_i$ the two conformal disk charts centered at $p,q$,
respectively, with $f_i(1)=\infty$. Put
\[
 D_\kap^s=\kap(G(\cdot,p)+G(\cdot,q)+G(\cdot,\infty)/2),\qquad
 W_i^\tau=(\gamma X+D_\kap^s+\tau)\circ f_i+
                      (2+\kap/2)\log|f_i'|_g .
\]
Let $N_i^\tau$ be their boundary lengths. Thus
\begin{equation}\label{remove}
             \lambda_\eta^0=e^{-(D_\kap^s+\tau)/2}(f_i)_*N_i^\tau .
\end{equation}
Write $\PP_0=P_\kap^{p,q}\otimes\PP_X$. Fix a smooth nonnegative
test $\varphi$ of integral one sufficiently near the disk center.
The two images of its support stay in disjoint small balls about
$p,q$ away from the root. Indeed conjugate the two centers and
root to $0,\infty,1$ in the corresponding order, and use Koebe's
quarter and growth theorems. Let
\[
 E_K=\{\max_i |W_i^0(\varphi)|\le K\},\qquad
 H_K'=\{\max_i |W_i^\tau(\varphi)|\le K\}.
\]

\begin{lemma}[Moment and Comparison]\label{mom}
For any $0\le\zeta<8$,
\begin{equation}\label{high}
 \E_0[\one_{E_K}\lambda_\eta^0(\Sph)^{\zeta/\kap}]
                                                    \le e^{C/\kap}.
\end{equation}
Under $\mathcal H=e^{-(4-3\kap/2)\tau/\kap}\dd\tau\,\PP_0$,
the joint image of $(W_i^\tau,N_i^\tau)$ has the representation
\begin{align}
 &C_\kap(p,q)e^{-u/2}e^{-(2-\kap)(t_1+t_2)/\kap}
                       \dd u\,\Pi(\dd Y_1,\dd Y_2),\qquad
 t_i=u-2\log L_i ,\label{pair}\\
 &(W_i^\tau,N_i^\tau)=(\gamma Y_i+D_\kap^b+t_i,e^{t_i/2}N_i^*).
 \nonumber
\end{align}
Here $\Pi$ consists of independent free boundary disk GFFs pinned
to zero boundary mean with kernel
$N(z,w)=-\log|z-w|-\log|1-z\bar w|$,
\[
 D_\kap^b=-\kap\log|z|-\kap\log|1-z|,\quad
 N_i^*=|1-x|^{-\kap/2}{:}e^{\gamma Y_i(x)/2}{:}\dd s(x),
 \qquad L_i=N_i^*(\T).
\]
In this representation the $\mathcal H$-mass on $H_K'$ of any
event $B$ in the pinned variables is at most
$e^{C_K/\kap}\Pi(B)^{1/2}$.
\end{lemma}

\begin{proof}
\lead{The measure identity.}
Uniformly embed the welding of weight-two disks
\cite[Theorem 1.1 and Lemma 3.4]{ahs}. Up to a scalar the embedded
measure is the product of the sphere Liouville field measure and
the unrooted loop measure. Mark one point by area on each specified
side and one point by common length, all unnormalized. In a plane
chart the area insertions have charge $\gamma$ and the seam
insertion has charge $\gamma/2$ by Gaussian translation
\cite[Lemmas 2.12, 3.6--3.7]{ahs}. The latter uses
\eqref{ambient} before rooting. Its content factor gives the rooted
measure times planar area by \cite[(4.6)]{zhan}. For successive
translations take three disjoint neighborhoods first, so earlier
insertions are smooth at later marks, and exhaust distinct triples.
The field weights are $2\Delta_\xi=\xi(Q-\xi/2)$ with
$Q=2/\gamma+\gamma/2$. These equal $2,2,d$ and the rooted factor
adds $2-d$ at the last mark.

Fixing the three positions is legitimate. The Haar image of any
ordered triple has density proportional to the inverse squared
product of the three pairwise distances, independently of the
original marked surface \cite[Lemma 2.14]{ahs}. The remaining
law in the three-point normalization therefore agrees for almost
every triple. The displayed weights give the three full Jacobians
under M\"obius change of chart, so a valid triple transports to
the desired one, using a regular chart at infinity.

For clarity, in a plane chart the sphere kernel used in \cite{ahs}
is $G(z,w)+a(z)+a(w)$ where
$a=\log|z|_++\frac14\log g-c_0/2$, $|z|_+=\max(1,|z|)$.
Subtracting $(Q/2)\log g$ leaves an excess background
$(5\gamma/2-2Q)a$ up to a constant. Write the old Gaussian as
$X+C$ by recentering the round mean, so
$\operatorname{Cov}(X(z),C)=a(z)-\ol a$. Absorbing $C$ into
the mode of density $e^{(5\gamma/2-2Q)c}\dd c$ tilts the Gaussian
by $e^{(2Q-5\gamma/2)C}$, canceling the excess. Scaling the
field by $\gamma$ gives $\mathcal H$ and $D_\kap^s$.

On the disk side the factor in welding is $\ell\dd\ell$ times
two copies of $\mathrm{QD}(\ell)$ and a uniform relative phase.
The length mark supplies $\ell$. Its location on the first disk
and the independent phase give two independent uniform boundary
fractions after cutting. On each disk one unnormalized area mark
and a probability boundary mark give $\mathrm{QD}_{1,1}(\ell)/\ell$
by \cite[Definition 2.10 and (3.2)]{ars}. The net measure is
$\dd\ell\,\mathrm{QD}_{1,1}(\ell)^{\otimes2}$.

The embedding of this marked disk has bulk and boundary charges
$\gamma,\gamma$ by \cite[Lemma 3.8 and Proposition 3.9]{ars}.
For $T(z)=i(1-z)/(1+z)$ the half-plane kernel pulls back to
$N+a_b(z)+a_b(w)$ with $a_b=2\log|T|_+-\log|T'|$.
Including $Q\log|T'|$ gives excess $(3\gamma/2-Q)a_b$ up to
a constant. Recenter by boundary mean exactly as above. The
scaled pinned field has shift $D_\kap^b$ and mode density
$e^{-(2-\kap)t_i/\kap}\dd t_i$. For the kernel $N$, semicircle
variance in a unit-speed flat chart is $2\log(1/r)+o(1)$ at
radius $r$. Indeed reflection combines the two logarithms into
twice the uniform circle potential at radius one after scaling,
which is zero. This gives the Wick convention in $N_i^*$.
The mixed second moment argument following \eqref{ambient} with
two logarithms gives the same measure in smooth alternate charts.
The derivative exponent $(2+\kap/2)/2-\kap/4=1$ is the boundary
Jacobian. At fixed $\ell$, each mode contributes $2/\ell$.
With $u=2\log\ell$, their product times $\dd\ell$ is
$2e^{-u/2}\dd u$, proving \eqref{pair}. The equality at $\tau=0$
in \eqref{remove} follows by integrating over $0\le\tau\le1$
and removing the common constant. No conditional version at a
single Lebesgue-null mode is used in deriving the identity.

\lead{Bounds on the scalar.}
Let $M$ be total Wick boundary mass before the factor at $1$.
By \cite[Theorem 1.1]{remy} and length bias,
\[
 \E M^v=(2\pi)^v\frac{\Gamma(1-\kap v/4)}
                         {\Gamma(1-\kap/4)^v},\quad v<4/\kap,
 \qquad
 \E L_i^v=\frac{\E M^{v+1}}{\E M},\quad v+1<4/\kap .
\]
For the second formula bias by a Wick mark at $x$. The resulting
factor at $y$ is $|x-y|^{-\kap/2}$. This follows first off a
small arc by Gaussian translation. On the arc the expected shifted
mass is bounded by a constant times the integral of this power,
uniformly in the smoothing, by the same mixed kernel bound.
Let the arc shrink and use rotation invariance. Thus
$\E L_i^{v/\kap+O(1)}\le e^{C/\kap}$ for every fixed $v<4$,
and $L_i\to2\pi$ in probability by the first two moments.

In the charts conjugated to $0,\infty,1$ let $r_i$ be the
derivative modulus at the center and put $L=\log(r_1r_2)$.
We have $r_i\le4$. Conditional on the loop the average of the two
$W_i^\tau(\varphi)$ equals $\tau+m+\gamma Z$ with $Z$ centered
Gaussian and
\[
 m=(1-\kap/4)L+O(1),\qquad \var Z=-L/4+O(1).
\]
On the two test supports distortion compares image distances to
$r_i$ times source distances and the round derivative to $r_i$.
The central pole contributes $-\kap\log r_i+O(1)$ and the
derivative contributes $(2+\kap/2)\log r_i+O(1)$.
The two individual variances are $-\log r_i+O(1)$ and the
cross covariance is bounded by separation. This proves both
estimates, including as either radius tends to zero.

Writing $b_0=4-3\kap/2$, integrate $\tau$ from $-K-m-\gamma Z$
to infinity to bound $\mathcal H(H_K')$ by
\[
 \frac{\kap}{b_0}\exp\{[b_0(K+m)+b_0^2\var Z/2]/\kap\}
 \le e^{C_K/\kap}
\]
after conditional Gaussian averaging. The coefficient of $L$ is
$b_0(1-\kap/4-b_0/8)>0$. Conversely the right side of
\eqref{pair} with scalar omitted has mass at least $e^{-C/\kap}$
on $0\le u\le1,\ \pi\le L_i\le4\pi,\ |\gamma Y_i(\varphi)|\le1$,
which implies $H_K'$ for large fixed $K$. This bounds
$C_\kap(p,q)$ above by $e^{C/\kap}$.

\lead{Moments.}
On $H_K'$ one has $t_i=-G_i+O_K(1)$ with
$G_i=\gamma Y_i(\varphi)$, and the allowed $u$-interval has length
at most $2K$. Insert $e^{\zeta u/(2\kap)}$ in \eqref{pair} and use
$u=(t_1+t_2)/2+\log L_1+\log L_2$. After integrating in $u$ the
density relative to $\Pi$ is bounded by
\[
 e^{C/\kap}\prod_i L_i^{\zeta/(2\kap)-1/2}
           \exp\{(2-\kap-\zeta/4+\kap/4)G_i/\kap\}.
\]
Choose a H\"older exponent $p>1$ with $p\zeta/2<4$ and use
the circle moments and Gaussian exponential formula. At $\zeta=0$
this argument also bounds the $L^2(\Pi)$ norm by $e^{C/\kap}$,
giving the event comparison. Finally on $E_K$, $0\le\tau\le1$
implies $H_{K+1}'$. Equation \eqref{remove} gives
$\lambda_\eta^0(\Sph)\le e^{C\kap}\ell$ and the mode interval
has mass at least $e^{-C/\kap}$. This proves \eqref{high}.
\end{proof}

\section{Control of the Mean Length Near Circles}\label{control}
Let $d_{\rm BL}$ denote bounded Lipschitz distance of finite
measures on the sphere, using test functions with both bounds
one. Write $s_L^g$ for round arclength on a generalized circle.

\begin{lemma}[Typical Loops]\label{good}
Fix a finite disk $B(0,R)$ and $0<\beta<1$. Outside a set of
$\nroot_\kap$-mass at most $Ce^{-c/\kap}$ among loops hitting
the disk, there is a common bound
\begin{equation}\label{frost}
              Q_\eta(B_g(x,r))\le C r^\beta\qquad
            (x\in\Sph,\ 0<r\le 4).
\end{equation}
For each fixed $\epsilon>0$ the pair $(\eta,Q_\eta)$ lies within
$\epsilon$ of $\{(L,s_L^g): |s|\le R\}$ with an exponentially
small exceptional mass, possibly with different constants.
The corresponding assertion holds locally at each given line
$L$ with $Q_\eta$ compared to $s_L^g$ after shrinking the loop
neighborhood.
\end{lemma}
\begin{proof}
Choose $p,q$ strictly on opposite specified sides of $L$.
Work in a neighborhood where this persists. The chart maps
$f_i$ converge uniformly on the closed disks as $\eta\to L$
by boundary convergence for Jordan domains with uniformly converging
boundary parametrizations (Rad\'o's theorem). The choice of the
preimage of the root is continuous by injectivity of the limit.
Interior derivatives converge locally uniformly in conformal
charts. Hence the two test images stay in fixed compact subsets
of the open sides, and the deterministic contributions to
$W_i^0(\varphi)$ are bounded, including the integrable logarithm
at the center. For $K$ sufficiently large,
\begin{equation}\label{fraction}
 \PP_X(E_K^c\mid\eta)\le Ce^{-c/\kap},\qquad
 \E_X[\one_{E_K^c}\lambda_\eta^0\mid\eta]
                                    \le Ce^{-c/\kap}Q_\eta .
\end{equation}
Indeed the Gaussian tests $T_i=(X\circ f_i)(\varphi)$ have bounded
variances. Under the Wick length bias at $w$, $\gamma T_i$ is shifted
by $(\kap/2)\operatorname{Cov}(T_i,X(w))$, where the potential
is bounded uniformly on the seam by the support separation.
The claim follows by Gaussian translation in \eqref{ambient},
first with circle averages and continuous bounded functions of
the tests, then by equality of finite joint measures.

\lead{All ball centers.}
Use a fixed tube about $L$ avoiding both test images and containing
all nearby loops in a smaller tube. For $x$ in the smaller tube
and small $r$, choose a mean-zero Cameron--Martin function $v_r$
equal to one on $B_g(x,r)$ and supported in the larger tube.
Its inverse squared norm is
\[
 V_r=\left(\frac1{2\pi}\int|\nabla_g v_r|^2\dd A_g\right)^{-1}
                    =\log(1/r)+O(1)
\]
uniformly in $x$. Use a logarithmic taper out to a fixed small
radius in a stereographic chart centered at $x$. Its energy in
this norm is $1/(\log(1/r)+O(1))$. Remove its mean of order
$1/\log(1/r)$ by a bump in a disjoint outer annulus, adding
$O(1/\log^2(1/r))$ energy.

Write $\gamma X=X^\perp+T v_r$ with $T$ independent of the
orthogonal part and of law $\mathcal N(0,\kap V_r)$.
On the loop neighborhood $E_K$ does not depend on $T$ and
$\lambda_\eta^0(B_g(x,r))=e^{T/2}W$ with $W$ independent of
$T$ conditionally on the loop. This also follows directly by
factoring the one Gaussian direction out of the Wick product.
Include the loop neighborhood in the event $E$ below, along
with $E_K$. By \eqref{high},
$\E_0[\one_E W^{\zeta/\kap}]\le
\exp\{(C-\zeta^2V_r/8)/\kap\}$.
Lower the moment to $s/\kap$ and restore $e^{T/2}$ to obtain
\[
 \|\one_E\lambda_\eta^0(B_g(x,r))\|_{s/\kap}
                         \le C r^{(\zeta-s)/8}
                           \quad(0<s<\zeta<8).
\]
By \eqref{fraction} and conditional Jensen the same bound, up to
a factor two, holds for $Q_\eta$ on the loop neighborhood.
Choose $(\zeta-s)/8>\beta$. On radius $r=2^{-k}$ nets of
$O(2^{2k})$ centers the mass of exceptions to the bound
$C_1 r^\beta$ has sum at most
\[
 \sum_{k\ge k_0}C 2^{2k}
    (C/C_1)^{s/\kap}2^{-ks((\zeta-s)/8-\beta)/\kap}.
\]
This is exponentially small for $C_1$ large. Use enlarged net
balls for arbitrary centers, and \eqref{high}, \eqref{fraction}
for the total mass and larger radii. The tubes can be chosen with
a positive margin for these enlargements.

\lead{Identifying the measure on a line.}
For $a>0$ small let $J_a$ average inside the disk at
$(1-2a)x$, $x\in\T$, with a smooth probability kernel of radius
$a$. Under $\Pi$ the following approximation holds for a fixed
continuous boundary test $\psi$ and $e>0$.
\begin{equation}\label{smooth}
 \lim_{a\downarrow0}\limsup_{\kap\downarrow0}\kap\log
 \Pi\left\{\left|N_i^*(\psi)-
    \int_\T\psi(x)e^{J_a(\gamma Y_i+D_\kap^b)(x)/2}\dd s(x)
              \right|>e\right\}=-\infty .
\end{equation}
To verify it, first smooth with Wick ordering and keep the weight
$\omega_\kap(x)=\psi(x)|1-x|^{-\kap/2}$ outside. At a small
fixed coupling $\lambda>0$ the $L^2$ difference of the smoothed
and limiting weighted Wick integrals tends to zero uniformly for
$\kap\le\kap_0$ small. The mixed covariance of two averages is
at most $C+2\log^+(1/|x-y|)$ and converges off the diagonal.
Use the ball estimate following \eqref{ambient} and
$|1-z\bar w|\ge|z-w|$. The mixed second moments have integrable
majorant
$C|1-x|^{-\kap_0/2}|1-y|^{-\kap_0/2}|x-y|^{-\lambda^2/2}$.
The Mehler operator of correlation $\gamma/\lambda$ sends
each Wick integral at coupling $\lambda$ to its counterpart at
$\gamma$ with the same deterministic weight. Nelson's inequality
\cite[\S1]{nelson} therefore bounds the $L^{1+\lambda^2/\kap}$
norm of the difference by that $L^2$ error. Markov's inequality
gives \eqref{smooth} for the Wick approximations. At fixed $a$
the variance correction and $J_aD_\kap^b$ vanish uniformly and
$\omega_\kap\to\psi$ in $L^1$. Restrict first to bounded
$\|\gamma J_aY_i\|_\infty$. The cost of the complement can be
made arbitrarily large at fixed $a$ by the Gaussian supremum bound.
This proves \eqref{smooth} in the displayed order of limits.

On $H_{K+1}'$ one has $|t_i|\le K+C+|\gamma Y_i(\varphi)|$.
By the event bound of Lemma~\ref{mom}, the mass with $|t_i|>J$
has arbitrarily large exponential cost for large fixed $J$.
On the remaining interval \eqref{smooth} transfers to $N_i^\tau$
and $e^{J_a W_i^\tau/2}\dd s$ by multiplication by $e^{t_i/2}$
and the same event bound. Integrate over $0\le\tau\le1$,
subtract the mode and divide by its interval mass. Thus at
$\tau=0$ on $E_K$ this approximation for any finite list of
tests has arbitrarily large cost of failure under $\PP_0$ by
taking $a$ small enough.

At fixed $a$, on loops sufficiently near $L$,
$J_a W_i^0$ is uniformly close to
$J_a(2\log|f_{i,L}'|_g)$ except with probability $Ce^{-c/\kap}$.
The deterministic terms converge on the compact test supports
by interior convergence. The transported kernels and their first
angular derivatives have uniformly bounded densities and hence
bounded variances when paired with $X$. For example the
$L^m$ norm in probability of the angular supremum is bounded
by $C_a\sqrt m$ using the one-dimensional Sobolev inequality
and Gaussian moments. This gives the exponential bound.
The limiting circle charts are smooth through the boundary, so
the displayed deterministic functions tend uniformly as $a\to0$
to $2\log|f_{i,L}'|_g$ on the circle. Choose $a$ first, the
neighborhood second and $\kap$ last.

It follows that on $E_K$ the length $\lambda_\eta^0$ is within
any fixed tolerance of $s_L^g$ except on an event of exponentially
small probability. Indeed finite tests including the constant
test suffice for a weak neighborhood, and the charts converge
uniformly. In \eqref{remove} the correction is bounded and tends
to one uniformly off small balls about the three marks. The limiting
arclength is diffuse, so first choosing closed balls of small
limiting mass controls this correction.

For the exceptional event just obtained, \eqref{high} with
$\zeta=1$ and H\"older show that its expectation weighted by
$1+\lambda_\eta^0(\Sph)$ is still exponentially small.
By Markov, outside an exponentially small set of loops this
conditional expectation is less than the tolerance. Integrate
each bounded Lipschitz test over the good part of $E_K$ and use
\eqref{fraction} for the rest. The mass of the truncated mean is
bounded by the mass of $s_L^g$ plus twice the tolerance, hence so
is the full mean up to a factor $(1-Ce^{-c/\kap})^{-1}$.
This proves the local assertion.

The normalizing masses for auxiliary anchors stay bounded above
and below by Proposition~\ref{linelaw}. A finite cover of the
compact line family and its exponential concentration complete
the proof.
\end{proof}

\begin{proof}[Proof of the conversion constant in Theorem~\ref{absolute}]
Choose nonnegative $f\in C_c(\C)$ with $\int f\dd^2w=1$.
The compact set of lines meeting its support has a finite cover
by the local neighborhoods in Lemma~\ref{good}. Take a continuous
loop cutoff $0\le b\le1$ equal to one there and supported in
this union, with the union contained in hitting some fixed disk.
On each neighborhood \eqref{fraction}, \eqref{high} and Jensen
give a bounded second moment of $Q_\eta(\Sph)$ under the finite
loop measure, uniformly for small $\kap$. Consequently
\begin{align*}
 \int b(\eta)\int f g^{-d/2}\dd Q_\eta\,\nroot_\kap(\dd\eta)
 &\longrightarrow \frac1{4\pi}\int_0^{2\pi}\int_\R
             \int_{L_{\theta,s}} f\,\dd s_{\rm Eucl}\dd s\dd\theta
 =\tfrac12 .
\end{align*}
Here we used Proposition~\ref{linelaw}, Lemma~\ref{good} and
uniform convergence of the test weights on the support.
By \eqref{ambient} and \eqref{palmmeasure} the left side is
$c_\kap\int f(z)\E_{\pal_\kap^{\infty\rightleftarrows z}}
 b(\eta)\dd^2z$. The integral tends to one by Lemma~\ref{palmlim}
and dominated convergence. This proves $c_\kap\to1/2$ without
uniform integrability of content on arbitrary exceptional loops.
The ordinary joint convergence follows at once from
Lemma~\ref{good}. Its conditional version follows in
Section~\ref{limit}.
\end{proof}

\subsection{Implication for the Path Large Deviation Principle}
The preceding limits did not assume an LDP for rooted loops.
The following application uses one explicit additional input.
Use the energy convention $\frac12\int\dot W^2$ for a chordal
driving function $W$ in half-plane capacity $2t$.

\begin{cor}[Raw Natural Time Under a Trace LDP]\label{path}
Assume the good LDP at speed $1/\kap$ for the based oriented
separators on the space allowing the anchors on their designated
closed sides, with loop Loewner energy $\IL$ as in
\cite[Theorem 1]{fixed}. Adjoin $M_\eta^g$, its total mass and
the rooted natural path rescaled to duration one. With weak
measure and uniform path topologies the good rate is $\IL$
on the graph of twice round arclength, twice the total round
length and constant round speed. Elsewhere it is infinite.
\end{cor}
\begin{proof}
For a fixed finite-energy loop $\eta_0$ the proof of
Lemma~\ref{good} has the following stronger local consequence.
For every tolerance $e>0$ and $J<\infty$ a neighborhood $O$ of
$\eta_0$ satisfies
\[
 \limsup_{\kap\downarrow0}\kap\log P_\kap^{A,B}
 \{\eta\in O,\ d_{\rm BL}(Q_\eta,s_{\eta_0}^g)>e\}\le-J.
\]
We justify both changes to that proof. First, in a bounded plane
chart for either component, the logarithmic derivative of its
disk map has finite Dirichlet energy by
\cite[Theorem 8.1]{wang}, with the opposite side containing the
chart pole. Hence $u=2\log|f'|_g\in H^1(\D)$ by Poincar\'e and
the finite area of the image. The averages $J_a u$ converge to
its trace in boundary $L^2$ by smooth approximation and the
uniform $H^1$ bound on the smoothing operator (average translations
of the contraction by $1-2a$). The $H^{1/2}$ trace bound gives
uniform exponential integrability of every linear order, by
$\|v\|_p\le C\sqrt p\|v\|_{H^{1/2}}$ for $p\ge2$ from
Hausdorff--Young and H\"older on Fourier coefficients. Thus
$e^{J_au/2}$ converges in $L^1$ to the trace exponential.
The latter gives round arclength. Indeed apply the same argument
to radial limits of the holomorphic logarithm of the plane
derivative, which converge in $H^{1/2}$ by the power series formula.
The angular derivatives of the radial maps converge in $L^1$.
Together with uniform boundary convergence this identifies the
absolutely continuous boundary parametrization and its speed.

Second, choose the cost of failure of \eqref{smooth} after transfer
larger than $J+1$, with $K$ fixed. At the resulting fixed $a$
truncate further to the event where both
$\|\gamma J_a(X\circ f_i)\|_\infty$ are small. The discarded
fraction of the conditional mean still satisfies \eqref{fraction},
with possibly smaller $c>0$. Indeed the smooth Gaussian process
is translated under length bias by a covariance potential bounded
by $C_a\kap$ since the supports are compactly inside the sides.
Use the same angular supremum estimate on this translated process.
On the truncated event the tests force closeness to the specified
arclength unless the transferred approximation fails. Only this
last exceptional mass enters the H\"older and Markov steps,
so their upper exponent is at most $-J$. The loss in the relative
bound only has to tend to zero. Restricting to the original
anchors costs a bounded mass ratio by Proposition~\ref{linelaw}.

The loop lower bound in a smaller open neighborhood minus this
error gives the joint lower bound at every graph point. On a
sublevel $\{\IL\le K\}$ the arclength assignment is continuous.
Otherwise a nearby point with arclength strictly outside the
tolerance ball would contradict its joint lower bound with $J>K$.
Thus graph sublevels are compact. For a closed set missing the
graph through height $K$, take finitely many such product
neighborhoods avoiding it and covering the loop sublevel.
The local errors cost at least $J>K$ and the complement costs
at least $K$ by the trace upper bound. Varying $K$ gives the
joint upper bound. By \eqref{constants}, deterministic division
by $c_\kap$ gives the graph with factor two. Equivalently shrink
each tolerance ball before this rescaling in the same argument.

Finally total mass is positive at finite rate. Under joint convergence
choose representatives converging uniformly with fixed endpoints.
Pull back the normalized measures to the parameter circle.
Every subsequential limit pushes to the required measure and
injectivity on that circle gives uniqueness. Diffuseness gives
uniform convergence of the cumulative functions based at the root,
and full support gives uniform convergence of their inverses.
Thus the natural paths converge at every finite-rate point,
sufficient for contraction.
\end{proof}

\section{The Area Variable and the Centered Field}\label{field}
\subsection{The Classical Solution}
The kernel $G$ satisfies $\Delta_g G(\cdot,p)=1/2-2\pi\delta_p$.
For fixed $v$, minimize \eqref{classical} in $t$ to get
$e^t\int e^{S+v}\dd A_g=\Astar$. The reduced functional is the
Dirichlet term plus $\delta\log\int e^{S+v}\dd A_g$ and a constant.
Jensen bounds the logarithm from below. Weak compactness,
Poincar\'e and Fatou give existence. Strict convexity of the
Dirichlet term on mean-zero functions and convexity of the
log integral give uniqueness. Integrability follows from the
two-dimensional exponential Sobolev inequality and
$e^S\in L^p(\dd A_g)$ for some $p>1$.
Variation at the minimum gives
\begin{equation}\label{eqn}
 \Delta_g v_*=2\pi\Lambda h^2-\delta/2,\qquad
 \Delta\log\rho=\pi\Lambda\rho^2\quad\text{off the finite poles}.
\end{equation}
For the second formula combine the Green terms with
$\Delta\log g=-2g$. The right side of the sphere equation
belongs to some $L^p$, $p>1$, by H\"older. Thus $v_*$ is continuous
by elliptic regularity and smooth off the marks. In a regular
chart about $p_j$, $h\asymp r^{-a_j}$ with $a_j=\chi_j/2<1$,
$r$ the distance to the mark. In particular, since variation of $t$ gives
$\int h^2\dd A_g=\Astar$, the measure
$\mu=h^2\dd A_g/\Astar$ is a probability whose density relative to
round area is bounded below by a positive constant and belongs
to $L^{1+\epsilon}(\dd A_g)$ for some $\epsilon>0$.

\subsection{An Exact Density in Logarithmic Length}
Use a fresh round GFF $X$ on the reference probability space and set
\begin{equation}\label{vars}
 Z_\gamma=\int{:}e^{\gamma X}{:}\dd\mu,\quad
 U_\gamma=X(\mu),\quad
 L_\gamma(\eta)=\int h\,{:}e^{\gamma X/2}{:}\dd Q_\eta,\quad
 R^\circ_\gamma(\eta)=e^{-\kap c_0/4}L_\gamma(\eta) Z_\gamma^{-1/2}.
\end{equation}
Here $X(\mu)$ is a Gaussian linear functional defined by the
finite Green energy, independent of $\gamma$ on this space.
Write $\E_{\rm c}$ for the probability obtained by reweighting
$X$ alone by
\begin{equation}\label{tilt}
 W_\gamma/\E W_\gamma,\qquad
 W_\gamma=Z_\gamma
    \exp\{-\delta(\log Z_\gamma-\gamma U_\gamma)/\kap\}.
\end{equation}

\begin{lemma}[Separating Area]\label{gamma}
The density in \eqref{tilt} is bounded in $L^p(\PP_X)$ for
every fixed finite $p\ge1$ as $\gamma\downarrow0$.
Under \eqref{joint} with the independent separator, the joint
law of the loop, area and length can be generated by sampling
$\eta$ and the centered field independently under $P_\kap^{A,B}$
and $\E_{\rm c}$, then independently taking
\[
 A_\gamma\sim\operatorname{Gamma}(\delta/\kap-1,\Lambda/\kap),
 \qquad \ell_\gamma=R^\circ_\gamma(\eta)\sqrt{A_\gamma/\Astar}.
\]
The Gamma parameters are shape and rate.
\end{lemma}
\begin{proof}
With the original field, set $a=e^tR_\gamma$. The mode contributes
$a^{s_\gamma-1}e^{-b_\gamma a}\dd a$ with
$s_\gamma=\delta/\kap-1,\ b_\gamma=\Lambda/\kap$ and leaves the
weight $R_\gamma^{-s_\gamma}$ on the field. Translate the old GFF
to $X+v_*/\gamma$. The Cameron--Martin pairing
$(v_*,X)_{\rm CM}=-\delta X(\mu)$ by \eqref{eqn} and round
centering, so the Gaussian density at the translated argument
contributes $\exp(\delta U_\gamma/\gamma)$ up to a constant.
The old $R_\gamma$ becomes
$e^{\kap c_0/2-t_*}\Astar Z_\gamma$. This proves \eqref{tilt}.
Substituting $t=\log(a/R_\gamma)$ in the length and using
\eqref{ambient} gives exactly \eqref{vars}. The continuous
Cameron--Martin shift commutes with the Wick limits by smoothing
and uniform convergence of its averages. For the poles, truncate
and exhaust. We verify almost sure positivity and finiteness of length.
The finite nonroot poles are missed, and on compact plane sets
\eqref{palmmeasure} integrates the local power against area.
At infinity $h g^{d/2}=O(|w|^{a_\infty-2d})$ and the power
bound need not be area integrable. Thus we treat the root separately.

To verify finiteness at the root, choose auxiliary centers off
the marks and take the tests in Lemma~\ref{mom} away from a fixed
ball about the root. On each event $E_K$ the single-center
projection argument of Lemma~\ref{good} for $\lambda_\eta^0$
works at the root without a loop neighborhood. Its bound is
$C r^{(\zeta-s)/8}$ in $L^{s/\kap}$ on that event.
Choose $(\zeta-s)/8>a_\infty$, with $a_\infty=0$ if unmarked.
Dyadic summation against $h$ gives a finite length. The countable
union over $K$ and a dense set of admissible center pairs has full
measure. This argument is before the tilt, which is absolutely
continuous.

We use the uniform bound in the proof of
\cite[Proposition 4.3, \S5.1, especially (5.6)]{lrv}
in the journal numbering.
\begin{equation}\label{lrv}
 \sup_{0<\gamma<\gamma_0}
 \E\exp\{-b(\log Z_\gamma-\gamma X(\mu))/\kap\}<\infty
                         \qquad(b>0).
\end{equation}
The two hypotheses there are (3.4), an $L^{1+\epsilon}$ density
relative to round area, and a positive lower bound. Both were
verified above. Only boundedness is used. The Wick covariance
formula gives $Z_\gamma=1+\gamma X(\mu)+O_{L^2}(\kap)$.
Indeed the squared remainder is the integral of
$e^{\kap G}-1-\kap G$ against $\mu^{\otimes2}$, bounded by
$C\kap^2$ by the power bounds on $\mu$. All fixed positive
moments of $Z_\gamma$ are uniformly bounded for small $\gamma$.
For integer moments use the product of pair factors
$e^{\kap G}$ and H\"older over the finitely many pairs.
Thus \eqref{lrv} and H\"older give bounded $L^p$ norms of
$W_\gamma$. Its logarithm is tight by the expansion, giving a
uniformly positive lower bound for $\E W_\gamma$.
\end{proof}

Let $V_\gamma=(2\gamma)^{-1}\log(A_\gamma/\Astar)$ and
$d_\gamma(v)=\Astar(e^{2\gamma v}-1)/\gamma$.
The density of $V_\gamma$ is
\begin{equation}\label{gauss}
 q_\gamma(v)=\frac{2\gamma(\delta/\kap)^{s_\gamma}
                         e^{-\delta/\kap}}{\Gamma(s_\gamma)}
 e^{-2\gamma v-(\delta/\kap)(e^{2\gamma v}-1-2\gamma v)} .
\end{equation}
It tends locally uniformly to
$q(v)=\sqrt{2\delta/\pi}\,e^{-2\delta v^2}$ by Stirling's formula.
For each fixed $m$,
\begin{equation}\label{envelope}
 (1+|d_\gamma(v)|^m)q_\gamma(v)\le C_m e^{-c_m|v|}.
\end{equation}
Indeed $e^x-1-x\ge c\min(x^2,|x|)$ and
$|d_\gamma(v)|\le 2\Astar |v|e^{2\gamma|v|}$.
For a continuous function $P$ of at most polynomial growth define
$Q_{\gamma,P}(v)=q_\gamma(v)P(d_\gamma(v))$ and
$Q_P(v)=q(v)P(2\Astar v)$. The convergence is uniform on $\R$.

With $y=\log l$ define the density against $\dd y$ for a bounded
loop test $b$ by
\begin{equation}\label{kernel}
 K_\gamma(b,P;y)=\int b(\eta)\,
    \E_{\rm c}\left[\frac1\gamma Q_{\gamma,P}
       \left(\frac{y-\log R^\circ_\gamma(\eta)}{\gamma}\right)\right]
                                             P_\kap^{A,B}(\dd\eta).
\end{equation}
Then $p_\gamma(l)=K_\gamma(1,1;\log l)/l$.
The ratio $K_\gamma(b,P;y)/K_\gamma(1,1;y)$ is the desired
conditional expectation with test $P((A_\gamma-\Astar)/\gamma)$.
Indeed the Jacobian from $v$ to $y$ is $\gamma$.
Equivalently reweight the loop and centered field by the
displayed kernel for $P=1$ and set $A_\gamma=\Astar(l/R^\circ_\gamma)^2$.
This defines a disintegration at every $l>0$. Positivity and
weak continuity follow from \eqref{envelope} and dominated
convergence at fixed $\gamma$, also for joint bounded continuous
tests of the loop and area. The density is everywhere positive,
so continuity selects a unique weakly continuous version.

\subsection{Controlling Field Errors Along Moving Loops}
Write $f_\eta=\int h\,\dd Q_\eta$. The random variables associated
to different deterministic measures below are all tested on the
same centered sphere field. No regularity of sample chaos as a
function of the line parameters will be assumed.

\begin{lemma}[Errors at Scale $\gamma$]\label{noise}
Suppose $Q_\eta$ satisfies \eqref{frost} with
$\beta>\max a_j$ and with a fixed constant, and $f_\eta$ stays
in a compact positive interval. There exist variables $\xi_\eta$
such that
\[
 \log R^\circ_\gamma(\eta)=\log f_\eta+\gamma\xi_\eta
\]
except on a field event of probability $O_m(\gamma^m)$ under
$\E_{\rm c}$ for every fixed $m$. Their moments of every fixed
order are uniformly bounded. If two sequences of such measures
converge weakly to the same limit as $\gamma\to0$, their
$\xi$ variables differ by $o(1)$ in centered probability.
All these assertions hold with $Q_\eta$ replaced by a
deterministic positive measure satisfying the same conditions.
\end{lemma}
\begin{proof}
The probability $\nu_\eta=hQ_\eta/f_\eta$ has a common power
bound on balls, of exponent $\beta-\max a_j>0$. If a ball is
within twice its radius of a pole, sum on dyadic annuli about
the pole. Otherwise bound the weight by $C r^{-\max a_j}$
at radius $r<1$. The same argument shows that $hQ_\eta$
converges weakly when $Q_\eta$ does. The probability $\mu$ has
a power bound as well. For any such probabilities $\nu,\nu'$
of exponent $\sigma>0$, integration in dyadic shells gives
\[
 \sup_w\int_{\distg(w,z)<r}
        (1+|G(w,z)|^2)e^{\lambda^2|G(w,z)|}\dd\nu'(z)
               \le C r^{\sigma/2}\quad(0<r<1)
\]
for $\lambda$ sufficiently small. In particular the covariance
$\iint G\dd\nu\dd\nu'$ is continuous along weakly convergent
sequences with the common bound, by cutting out the diagonal.

For $a=1/2$ or $1$ the Wick integral obeys
\begin{equation}\label{first}
 \int{:}e^{a\gamma X}{:}\dd\nu
           =1+a\gamma X(\nu)+O_{L^m(\PP_X)}(\gamma^2)
\end{equation}
for every fixed finite $m$, uniformly in these probabilities.
For $m=2$ use the covariance remainder as in Lemma~\ref{gamma}.
For $m>2$, apply Nelson's inequality with correlation
$1/\sqrt{m-1}$ to the remainder at coupling $\gamma\sqrt{m-1}$.
This replaces that coupling by $\gamma$ also in the first chaos.
H\"older and Lemma~\ref{gamma} transfer all fixed moment bounds
to the centered law.

Use $\mathcal L_0(x)=\log(\max(1/2,\min(3/2,x)))$ and take
\[
 \gamma\xi_\eta=-\kap c_0/4+\mathcal L_0(L_\gamma(\eta)/f_\eta)
                                    -\tfrac12\mathcal L_0(Z_\gamma).
\]
The truncation error event has the asserted probability by
\eqref{first}. Since
$|\mathcal L_0(1+x)-x|\le C x^2$,
\[
 \xi_\eta=\tfrac12(X(\nu_\eta)-X(\mu))+O_{L^m(\E_{\rm c})}(\gamma).
\]
The continuity of the Green covariance proved above gives
$L^2(\PP_X)$ convergence to zero of the difference of the
linear terms when the measures approach the same limit.
Absolute continuity with the uniform $L^2$ bound in
Lemma~\ref{gamma} gives the last assertion. The integrals can
be chosen measurably in the measures by using smooth GMC
approximations and an $L^2$ limit. More explicitly the power
bound gives a common integrable near-diagonal bound for mixed
second moments, and convergence away from the diagonal is uniform.
Choose a subsequence with summable successive $L^2$ errors and
take the pointwise limit where it exists. This suffices for all
integrated identities by Fubini.
\end{proof}

\section{Moving a Line Through a Regular Level}\label{regular}
\subsection{Classical Geometry}
At a pole of order $2a$ the planar density is comparable locally
to $r^{-a}$. At infinity $\rho(w)\asymp |w|^{-2+a_\infty}$.
First and second derivatives of $\rho$ off the marks are bounded
by these respective upper bounds times $C r^{-j}$, $j=1,2$,
with $r=|w|$ in the far region. For example, rescale a disk
of radius $r/4$ at distance $r$ from a finite pole.
The function $\log\rho+a\log r$ is bounded there in rescaled
coordinates. By \eqref{eqn} its rescaled Laplacian is
$\pi\Lambda r^{2-2a}$ times the exponential of twice this bounded
function. Interior elliptic estimates first give a uniform
$C^{1,\epsilon}$ bound on a smaller disk, then a second derivative
bound. Invert at infinity for the other estimate. The same local
derivative statement holds for $h$ in regular sphere charts.

All line integrals are finite and continuous. A ball of radius
$r$ about a finite pole contributes at most $Cr^{1-a}$ by
projection on the line, and dyadic shells bound the part outside
radius $R$ by $CR^{-1+a_\infty}$. These estimates are uniform in
the line. Cut out those regions and then remove the cutoffs.
The cylinder strip has connected compact closure, so its image
is a compact interval bounded away from zero. On an offset interval
avoiding all projected finite poles one has
\[
 F_{ss}=\int_\R\Delta\rho(s n_\theta+u n_\theta^\perp)\dd u>0 ,
\]
by the derivative bounds, integration in $u$ and
$\Delta\rho=\pi\Lambda\rho^3+\rho|\nabla\log\rho|^2$.
At least one such interval has positive length inside the strip.
This proves nondegeneracy.

Away from incidence with $D$ the same bounds give $C^2$ regularity
in $(\theta,s)$, since each angular derivative costs at most one
power of distance in the tail. On lines through a single point
$q\in D$, parameterize by $q+u n_\theta^\perp$. One angular
derivative at fixed $u$ gains a factor $|u|$ at $q$ and is
integrable even there. Thus the restriction is $C^1$.

\begin{proposition}[Strict Convexity and the Exceptional Set]\label{pencil}
Length is strictly convex along a parallel family away from
incidence with a pole. In a pencil of lines rotating about $q$
it is strictly convex in angle on every interval on which the
lines meet no pole other than possibly $q$. Every level in the
closed strip has only finitely many incidences with $D$.
There are only finitely many nonregular values. In particular
\begin{equation}\label{max}
 l_+=\max\{F(L): L\text{ meets }[A,B]\text{ and contains
                 two distinct points of }D\}.
\end{equation}
In this maximum orientation can be omitted.
\end{proposition}
\begin{proof}
The parallel case was just proved. For the pencil write
$z=q+u e$, $e=n_\theta^\perp$, and let subscripts $u,n$ denote
tangential and normal derivatives. Put $H(\theta)=\int\rho(z)\dd u$.
Differentiating twice and integrating by parts gives
\begin{align}
 H''(\theta)&=\int_\R (u^2\rho_{nn}-u\rho_u)\dd u
             =\int_\R u^2\Delta\rho\,\dd u-H(\theta)\nonumber\\
 &=\int_\R \rho\left[(1+u\partial_u\log\rho)^2+
             u^2(\partial_n\log\rho)^2+\pi\Lambda u^2\rho^2
                    \right]\dd u>0. \label{squares}
\end{align}
Indeed $u\rho$ and $u^2\rho_u$ vanish at both infinities and
on both sides of zero, even when $q$ is singular. The bounds
at zero are $O(|u|^{1-a_q})$ and at infinity
$O(|u|^{-1+a_\infty})$. Both angular derivatives of the integrand
are bounded on compact angle subintervals by an integrable
multiple of $|u|^{-a_q}$ near zero and $|u|^{-2+a_\infty}$
near infinity. Take $a_q=0$ at a regular point. In particular
$\int u\rho_u=-H$ and $\int u^2\rho_{uu}=2H$. Completing the
square using the first equality proves \eqref{squares}.

For each $q\in D$, the pencil splits into finitely many intervals
at incidences with the other points of $D$. On each interval
there are at most two solutions of $H=l$ and at most one
stationary point. This deals with all incidences and all their
possible failures of regularity. At a line through no points
of $D$, fix the strict side of every point. There is at most
one stationary line for each such pattern. Indeed write an
oriented line as the zero set of an affine function positive
on its left. Interpolate two such functions linearly. The
prescribed signs persist. For parallel lines the interpolation
is a parallel family, after choosing equal unit normals.
Otherwise the lines rotate monotonically in angle about their
intersection, as the normal is a positive combination of two
independent normals. At two stationary lines the derivatives
along this same family would both vanish, contradicting strict
convexity. There are finitely many patterns.

Finally a maximizing weak separator meeting no point of $D$
admits a short interval of parallel translates within the strip.
One containing just $q\in D$ admits a short interval of rotations
about $q$ in the closed strip, including when $q$ is an anchor.
Both alternatives contradict strict convexity. A line containing
both anchors is already listed. This proves \eqref{max}.
\end{proof}

\begin{lemma}[A Transverse Motion]\label{flow}
At a line satisfying the regularity conditions, there is a
one-parameter group $T_t$ of plane translations or rotations
preserving the root, and a time interval $[-a,a]$, such that
$\frac{\dd}{\dd t}\log F(T_tL)$ is positive and bounded away
from zero there for all lines $L$ sufficiently close to that line.
If the line contains a point $q$ of $D_0$, use rotations about $q$.

More generally let $\eta_j\to L$ in this neighborhood,
$\kap_j\to0$ and $Q_{\eta_j}\to s_L^g$ with a common bound
\eqref{frost} for $\beta>\max a_j$ (the maximum is over marks).
Then
\begin{equation}\label{c1}
 f_j(t)=\int h(T_t w)j_{T_t}(w)^{d_j}\dd Q_{\eta_j}(w)
                  \longrightarrow F(T_tL)
                           \quad\text{in } C^1[-a,a] .
\end{equation}
\end{lemma}
\begin{proof}
At a line avoiding $D_0$, normal translation and rotation about the
origin span the two coordinate directions. At a singleton incidence
use the rotation specified in the statement. Reverse time if needed.
Choose the neighborhood and interval small enough that all other
finite marked points are avoided throughout the motion.
The possible pole at infinity is fixed by every motion.

Near any fixed pole the infinitesimal vector field of the motion
vanishes at least linearly. Thus $h\circ T_t$ and its time
derivative are bounded there by $C r^{-a_i}$, uniformly in $t$.
The round derivatives $j_{T_t}$ are smooth and bounded above and
below. The power bound makes all omitted pole balls contribute
$O(r^{\beta-a_i})$ to both integrals in \eqref{c1}, including
for the limit measure. Off the balls the integrands and derivatives
are continuous and uniformly approximable by a finite family
of tests, using smooth cutoffs and compactness of time.
The support of the moving loops stays away from the remaining
poles. This proves \eqref{c1}. Round arclength on nearby circles
has uniform linear ball bounds and varies weakly continuously.
Applying the same argument to these circles proves continuity of
the chosen directional derivative across the incidence curve.
Shrink the neighborhood and interval to keep its sign and lower
bound.
\end{proof}

For an interior value there are strict separators with length
larger and smaller, by density. The strict strip is connected,
so it contains a line at this level. If that line contains a pole
and is regular, rotate about the pole and vary the initial offset
by a small nonzero amount. By strict monotonicity and continuity
the level is still crossed, now on a line avoiding all marks.
It follows that $\mathcal C_l(1)>0$ for regular interior $l$.
Finiteness is proved below by the same coordinates as the local
limit.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\begin{scope}
\fill[sea!5] (-2.4,-1.05) rectangle (2.4,1.07);
\foreach \a in {-19,-10,10,19}{
\draw[steel!55] (0,0)--(\a:2.28) (0,0)--(\a+180:2.28);}
\draw[sea,very thick,-{Latex[length=2mm]}] (-2.28,0)--(2.28,0);
\draw[brick,thick,-{Latex[length=1.6mm]}] (1.2,-.39) arc (-18:18:1.26);
\fill[brick] (0,0) circle(2.3pt) node[above=4pt] {$q$};
\filldraw[ink] (-1.05,.71) circle(1.9pt) node[above] {$A$};
\filldraw[ink] (-.78,-.67) circle(1.9pt) node[below] {$B$};
\node[ink] at (0,-1.41) {Rotation fixing a pole};
\end{scope}
\begin{scope}[shift={(6.15,0)}]
\draw[-{Latex[length=1.5mm]},steel](-2.15,0)--(2.2,0)node[right]{$t$};
\draw[-{Latex[length=1.5mm]},steel](-1.92,-1.07)--(-1.92,1.21);
\draw[brick,dashed,thick](-1.9,.28)--(2,.28)node[right]{$y$};
\draw[sea,very thick] (-1.75,-.85)..controls (-.7,-.07) and (.3,.42)..(1.9,1.02);
\draw[brick,thick,|-|] (.08,-.42)--(.86,-.42);
\node[brick,below,font=\scriptsize] at (.47,-.45) {width of order $\gamma$};
\draw[densely dotted,steel] (.08,-.41)--(.08,.12) (.86,-.41)--(.86,.46);
\node[sea] at (-.67,.78){$\log F(T_tL)$};
\node[ink] at (0,-1.41){A transverse crossing};
\end{scope}
\end{tikzpicture}
\caption{A schematic regular contact. Translating across $q$ would
differentiate a singular power. Rotation about $q$ differentiates along
the contact family. The log-length kernel resolves a time interval
of order $\gamma$ around the crossing.}
\end{figure}

\subsection{A Bounded Density}
The convexity calculation also controls angles where the offset
derivative vanishes. In particular the one-dimensional square-root
bound for a single direction in \cite{rooted} can be improved
after angular integration.

\begin{proposition}[Global Density Bound]\label{bounded}
Under the limiting line law of Theorem~\ref{absolute}, the length
has a bounded density. Formula \eqref{coarea} gives a version at
regular levels. At a nonregular level let $\mathcal C_l^{\rm reg}$
denote the same integral with stationary lines omitted. Then
$\sup_l\mathcal C_l^{\rm reg}(1)<\infty$ and this quantity at
each interior level is strictly positive.
\end{proposition}
\begin{proof}
Use finitely many rotated and, if needed, oppositely oriented
charts $y=mx+b$ with $|m|,|b|$ bounded. The line measure has
bounded density in such charts, since its Jacobian is
$(1+m^2)^{-3/2}$. Split each rectangular chart along the
incidence lines of $D$ in the parameter plane. Each remaining
open cell is convex, and we retain the ones in the strict strip.
Write $H(m,b)$ for $F$ in one such cell.

On any unit-speed straight segment $(m,b)+t(a,c)$ in the cell,
with derivative denoted by a dot, we claim
\begin{equation}\label{uniformconv}
            \frac{\dd}{\dd t}\big[(1+m(t)^2)\dot H(t)\big]\ge c_1>0
\end{equation}
uniformly. If $a\ne0$ the lines rotate about their common point
with first coordinate $-c/a$, and $\dot\theta=a/(1+m(t)^2)$.
Hence the left side equals $(1+m(t)^2)\dot\theta^2 H_{\theta\theta}$
with the angular derivative taken in this pencil.
In \eqref{squares}, $|\dot\theta u|=|ax+c|/\sqrt{1+m(t)^2}$
at abscissa $x$. Retain the term with $\pi\Lambda\rho^3$ and
integrate over $-1\le x\le1$. On the resulting compact set
$\rho$ has a positive lower bound, so the answer is bounded
below by a fixed positive multiple of
$\int_{-1}^1(ax+c)^2\dd x\ge2/3$. If $a=0$ use the parallel
second derivative with normal speed $|c|/\sqrt{1+m^2}$,
giving the same bound.

Choose a minimizer of $H$ on the closure of the cell. Along
any unit ray from this point entering the open cell the weighted
derivative in \eqref{uniformconv} has nonnegative right limit
at zero, since otherwise the continuous value there would not
be minimal. Thus at radial distance $r>0$, $H_r\ge c_2r$.
For every Borel set $E$ the polar area integral of
$\one_{\{H\in E\}}r\dd r$ on this ray is at most $|E|/c_2$.
Integrate over directions and sum the finitely many cells.
Their edges have zero area. This proves the bounded density.
The same polar substitution bounds the smooth-level integral
pointwise since on the part inside the open cell the radial
Jacobian is $r/H_r\le1/c_2$. Use overlapping charts whose
interiors cover all lines, so no artificial chart edge is lost.
Ordinary coarea off the finitely many incidence curves and
stationary points identifies the asserted density version.

Finally, the strict strip is open, connected and two-dimensional.
It is still path connected after removal of the finite set of all
nonregular lines. Between strict separators of lengths below and
above any given interior value we therefore find a regular line
at that value. A pole incidence can be moved off the pole as
in Lemma~\ref{flow}. A smooth subarc of positive weight results.
\end{proof}

\section{A Local Limit at Exact Length}\label{limit}
\subsection{Averaging the Density}
We work first with the unnormalized rooted measure at infinity.
For any bounded continuous loop cutoff $b$ supported near a
regular line, multiply by the indicator $I_{A,B}$ of strict
oriented separation. Allow an additional bounded continuous
dependence on $M_\eta^g$. By invariance, an integral of this
test against the kernel in \eqref{kernel}, with $\nroot_\kap$
in place of $P_\kap^{A,B}$, is unchanged by applying $T_t$
to the loop in every factor. In particular we evaluate the field
on the moved loop in the original sphere. We do not move the
heavy marks or change field law. Average in $t$ with a continuous
nonnegative weight $\omega$ of integral one compactly supported
in $(-a,a)$.

Choose the support and time interval small enough that all inverse
images of the support lie in a smaller neighborhood whose closure
is in the neighborhood of Lemma~\ref{flow}. These loops hit
a fixed finite disk. This is possible by uniform continuity of
the motions about the given line. Use a fixed
$\beta\in(\max a_j,1)$ and the ball bound from Lemma~\ref{good}.
On this compact family of limiting lines, \eqref{c1} and positivity
give fixed bounds
\begin{equation}\label{der}
 0<c\le f_\eta(t)\le C,\qquad
 c\le \partial_t\log f_\eta(t)\le C,\qquad
 f_\eta(t)=\int h(T_t w)j_{T_t}(w)^d\dd Q_\eta(w)
\end{equation}
on the indicated inverse images except for exponentially small
mass. In fact failure along any sequence satisfying the common
ball bound and approaching the compact arclength graph would
contradict \eqref{c1}. Here and below, for each fixed graph
tolerance the exceptional mass is exponentially small.
By \eqref{envelope} its contribution to the averaged density is
$O(\gamma^{-1}e^{-c'/\kap})$.

\begin{lemma}[Averaging Across a Level]\label{average}
Fix $y_j\to y=\log l$ with $l$ regular and interior.
Consider a sequence of loops as in \eqref{c1} with \eqref{der}.
Let $k(t)=\log F(T_t L)$. In the averaged kernel for these
loops the limiting contribution is zero if there is no crossing
of $y$ on $[-a,a]$. Otherwise, for $k(t_\circ)=y$, it is
\begin{equation}\label{avg}
 \frac{\omega(t_\circ)\, b(T_{t_\circ}L,2s_{T_{t_\circ}L}^g)
                     I_{A,B}(T_{t_\circ}L)}{k'(t_\circ)}
                \int_\R Q_P(v)\dd v ,
\end{equation}
provided the crossing with nonzero weight and test avoids the
anchors. The averaged integrals are bounded uniformly in the
loops satisfying the bounds.
\end{lemma}
\begin{proof}
Set $k_j=\log f_{\eta_j}$. Suppress the index on $\gamma$.
Write $b_j(t)$ for $\omega(t)$ times the moved test and
indicator. By \eqref{move} the measures $Q_{T_t\eta_j}$
obey a common power bound. They converge weakly to the moved
arclength along every sequence of times converging to $t$.
The same holds with factor two for $M^g$ by \eqref{constants}.
Lemma~\ref{noise} and \eqref{envelope} replace the averaged
kernel, at error $O_m(\gamma^{m-1})$, by
\[
 \int_{-a}^a b_j(t)\,
   \E_{\rm c}\left[\frac1\gamma Q_{\gamma,P}
         \left(\frac{y_j-k_j(t)}{\gamma}-\xi_{T_t\eta_j}\right)\right]
                 \dd t .
\]
Use $v=(y_j-k_j(t))/\gamma$, with inverse $t_j(v)$ on its
image $J_j$. The resulting integral is
\begin{equation}\label{matrix}
 \int_{J_j}\frac{b_j(t_j(v))}{k_j'(t_j(v))}
   \E_{\rm c}\!\left[Q_{\gamma,P}
               (v-\xi_{T_{t_j(v)}\eta_j})\right]\dd v .
\end{equation}
For $|v|\ge1$, on $|\xi|\le|v|/2$ use \eqref{envelope}
and on the complement use the uniform second moment of $\xi$.
Together with \eqref{der} this gives a common integrable
bound $C/(1+v^2)$, including for polynomial $P$.

In the interior crossing case every fixed $v$ eventually belongs
to $J_j$ and $t_j(v)\to t_\circ$. The prefactor converges to the one
in \eqref{avg}, by side stability and continuity. At a vanishing
test or weight no side condition is needed. Replace
$\xi_{T_{t_j(v)}\eta_j}$ by $\xi_{T_{t_j(0)}\eta_j}$ in the
expectation. Their difference tends to zero in centered probability
by Lemma~\ref{noise}. Uniform convergence to the bounded uniformly
continuous $Q_P$ justifies the replacement for each $v$.
The same integrable bound holds after replacement. Thus
\eqref{matrix} differs by $o(1)$ from its limiting prefactor
times
\[
 \int_\R\E_{\rm c}Q_P(v-\xi_{T_{t_j(0)}\eta_j})\dd v
                           =\int_\R Q_P(v)\dd v .
\]
One applies dominated convergence to the difference. No limiting
distribution of the random translation is required.
For an endpoint crossing the weight vanishes nearby. With no
crossing, each fixed $v$ eventually has no preimage. The same
domination proves both assertions.
\end{proof}

\subsection{From the Averaged Integral to the Circle Law}
\begin{proof}[Proof of Theorems~\ref{main} and \ref{areathm} and the
conditional part of Theorem~\ref{absolute}]
Restrict first to a small cutoff as above. In the limiting
integral over base lines the prohibited crossings in
Lemma~\ref{average} have zero measure. In fact the level meets
the incidence curves in finitely many lines. Each such line
sweeps out a smooth one-dimensional orbit under inverse motion.
These orbits have zero $\dd\theta\dd s$ measure. This also deals
with poles. The conclusion uses regularity along the contact
curve, even when the anchor itself carries no charge.

We spell out the limiting integration. The restrictions of
$(\eta,Q_\eta)$ to hitting a sufficiently large fixed disk converge
as finite measures to \eqref{haar} on the arclength graph by
Proposition~\ref{linelaw} and Lemma~\ref{good}. One can couple a
sequence of these pairs to converge almost surely after normalizing
the masses, using a separable metric completion. The loop space is
separable by uniform approximation of representatives, and the
limit is supported on actual Jordan loops. Set the averaged
integrand to zero on failures of \eqref{frost} or \eqref{der}
in the chosen neighborhood, with the negligible error estimated
above. Along every sequence of good pairs converging to the graph,
Lemma~\ref{average} applies, except on the null orbits. If the
limiting base line is outside the closed union of inverse images
of the support, all integrands eventually vanish. The common
bound and the vanishing failure probability give convergence
of the integrals, by passing to almost surely good subsequences
if necessary. The hitting masses converge as well.

It remains to integrate \eqref{avg} against
$\dd\theta\dd s/(4\pi)$. Denote by $V$ the velocity field of
$T_t$ in line coordinates. These motions preserve
$\dd\theta\dd s$ since a translation adds $n_\theta\cdot v$ to $s$,
and a rotation about the origin adds a constant to $\theta$.
On the smooth part of the level set use arclength $r$ and write
the crossing line as $L(r)$. The base line is $T_{-t}L(r)$.
Its absolute Jacobian in $(r,t)$ is
\[
 |\det(L'(r),V(L(r)))|
             =\frac{|V\log F|}{|\nabla\log F|}(L(r)).
\]
This cancels the derivative in \eqref{avg}. The map is injective
for contributing pairs because a base line has at most one
crossing in the chosen interval. Apply the change of variables
on level arcs and exhaust the open part away from contacts.
The omitted orbits have zero base mass, and the uniform integral
bound proves finiteness, first for nonnegative cutoffs.
Integration of $\omega$ gives one. The unnormalized limit at
this cutoff is therefore
\[
 \frac{l}{4\pi}\int_{\mathcal D\cap\{F=l\},\ L\cap D=\varnothing}
       \frac{b(L,2s_L^g)}{|\nabla F|}\dd\cH^1
                      \int_\R Q_P(v)\dd v .
\]

For the global argument use a finite partition around the compact
set of weak separators with $F=l$. For example choose finitely many
smaller metric balls covering it whose doubled closures lie in
the chosen neighborhoods. Use continuous bump functions supported
there and normalize their sum to one on a neighborhood, retaining
a continuous remainder away from the set. All separating loops
hit a fixed disk. On the remainder, outside exponentially small
mass, $\log f_\eta$ stays a fixed distance from $y$. Indeed any
contrary sequence approaching the compact graph with the ball
bound has a subsequential limit on a weak separator, and truncating
the pole balls proves convergence of $f_\eta$ there. Here use
the weak side constraints of the closures, since strict separation
need not persist at contact. The same compact argument bounds
$f_\eta$ above and away from zero. In the kernel the contribution
of the remainder tends to zero by \eqref{envelope} and
Lemma~\ref{noise}. Outside $|\xi_\eta|>c/\gamma$ and the clipping
event it is exponentially small in $1/\gamma$, and those two
events have probability $O_m(\gamma^m)$.

Divide by the separating mass, which tends to $|A-B|/(2\pi)$.
For a loop test alone we have proved
\begin{equation}\label{final}
 K_\gamma(b,P;\log l_\gamma)\longrightarrow
        l\,\mathcal C_l(b)\,\E P(N),\qquad
                 N\sim\mathcal N(0,\delta/\Lambda^2),
\end{equation}
since $2\Astar v$ under density $q$ has that law.
The same formula holds with the indicated measure coordinate.
Taking constant tests proves the density assertion. Taking ratios
proves the conditional convergences, including the first two
moments. Product tests identify joint weak convergence since
both marginal laws converge to tight limits. The sequential
argument is uniform over shrinking windows, since any failure
would yield a contradicting sequence of lengths. Integrate the
density against $\dd l$ on the window and mix the conditional
kernels with these weights.
\end{proof}

\section{Critical Lengths and Tests of the Argument}\label{exceptions}
\subsection{What Remains True at Every Attainable Length}
\begin{proposition}[Support and Symmetries]\label{support}
For every $l\in[l_-,l_+]$ and $l_\gamma\to l$, the conditional
loop at $l_\gamma$ concentrates on the weakly separating lines
of length $l$. Its total area tends in probability to $\Astar$.
The same is true for the shrinking windows in
Theorem~\ref{main}. If the level consists of one unoriented line,
the unoriented law converges to that line. More generally, if a
finite group preserving the experiment acts transitively on a
finite set of all limiting candidates, the limiting law is
uniform on that set. This applies to either oriented or
unoriented candidates with their corresponding group action.
\end{proposition}
\begin{proof}
We give the exponential argument because at these levels the
denominator need not have a finite nonzero limit.
For fixed small $e>0$, the probability of
$|\log R^\circ_\gamma-\log f_\eta|>e$ on the common bounds of
Lemma~\ref{noise} is at most $C_e e^{-c_e/\kap}$.
Indeed for either Wick integral compare at a small fixed coupling
$\lambda>0$ with its mean one by the Mehler operator as in
\eqref{smooth}. The $L^2$ error there is at most $C\lambda$
uniformly by the power bound, so choose $\lambda$ small relative
to the tolerance before applying the moment $1+\lambda^2/\kap$.
Cauchy--Schwarz transfers the exponential bound by Lemma~\ref{gamma}.
This argument treats the two integrals before the logarithms.

For any fixed neighborhood of the candidate set, compactness
as in the remainder estimate above gives a positive gap in
$\log f_\eta$ outside it on good separating loops. For each fixed
gap the mass of the exceptional loops is exponentially small
by Lemma~\ref{good}. For $|\gamma v|\ge e$ formula \eqref{gauss}
gives $q_\gamma(v)\le C_e e^{-c_e/\kap}$. Thus the density
outside the neighborhood has a strictly negative upper exponent
on the $1/\kap$ scale. The same estimate excludes area outside
any fixed neighborhood of $\Astar$, directly from the kernel.

The full density has exponent zero. For the lower bound, every
fixed open band $|\log f_\eta-\log l|<e$ has positive limiting
inferior probability by the full support of the line law on
the closed strip, the ball bounds and continuity of $F$.
The corresponding band of width $2e$ for $\log R^\circ_\gamma$ also
has this property. On it \eqref{gauss} gives a lower exponent
at least $-C e^2$ for all lengths sufficiently near $l$.
Send $e$ to zero. The upper bound follows from the bounded
density $q_\gamma$ and the prefactor $1/\gamma$. Division gives
the two concentration assertions, uniformly along shrinking
windows as before. A symmetry preserving length preserves the
continuous conditional kernel at every length by uniqueness.
Any subsequential limit on the finite transitive set is therefore
uniform. Compact approximation gives subsequences as in
Proposition~\ref{linelaw}.
\end{proof}

\subsection{What Is Undetermined at an Exceptional Value?}
\begin{cor}[Possible Atoms and Total Variation]\label{atoms}
At every interior $l$, let $\mathcal B_l$ be the finite set of
lines of length $l$ in the closed strip failing the regularity
conditions. Every subsequential limit of the loop given exact
$l_\gamma\to l$ has the form
\begin{equation}\label{residue}
 c\,\mathcal C_l^{\rm reg}+\sum_{L\in\mathcal B_l}c_L\delta_L,
 \qquad c,c_L\ge0,\quad
 c\,\mathcal C_l^{\rm reg}(1)+\sum c_L=1 .
\end{equation}
The same holds on shrinking windows. Globally, the marginal
length densities converge in $L^1(\dd l)$ to the bounded
classical density.
\end{cor}
\begin{proof}
For any bounded continuous cutoff supported away from
$\mathcal B_l$, the proof of \eqref{final} applies unchanged
near all contributing lines. Indeed it only requires regular
motions there and finitely many incidences at the specified
level. In the length coordinate the unnormalized limit for
$P=1$ is $\mathcal C_l^{\rm reg}(b)$.
A nonnegative cutoff with positive limit exists by
Proposition~\ref{bounded}, so $\liminf p_\gamma(l_\gamma)>0$.
Pass to a further subsequence along which its reciprocal tends
to $c\ge0$. Testing away from the finite set and exhausting its
complement identifies the measure there as
$c\,\mathcal C_l^{\rm reg}$. Proposition~\ref{support} supplies
the support assertion. On windows use their probability divided
by their width in place of the density and integrate the same
localized limits. Finally $\mathcal C_l(1)$ integrates to one
over the regular interior lengths by Proposition~\ref{bounded}.
Pointwise convergence there and dominated convergence of the
minimum of the two densities give $L^1$ convergence by subtracting
twice the integral of the minimum from two.
\end{proof}

\subsection{The Weight of a Smooth Minimum}
There is a sharper description of the possible atoms at stationary
lines missing the finite marks. The probability in the following
formula involves an ordinary area draw. It can be studied without
conditioning on a rare event.

Fix a strictly separating stationary line $L=L_{\theta_0,s_0}$
missing $D_0$. Write $l_0=F(L)$, let $H=\nabla^2_{\theta,s}F(L)$
and put
\[
 J_L=\frac{2\pi}{2|A-B|\sqrt{\det H}},\qquad
 T_z w=R_{z_1}w+z_2 n_{\theta_0+z_1},\quad z=(z_1,z_2),
\]
where $R_{z_1}$ rotates about zero. The Hessian is positive definite
by \eqref{uniformconv} and stationarity. For small $a>0$ choose
a continuous probability density $\omega$ compactly supported in
$|z|<a$. Take a small open loop neighborhood $U$ of
$\{T_z^{-1}L:|z|\le a\}$. For loops in $U$ put
\[
 \varphi_\eta(z)=\log\int h(T_z w)j_{T_z}(w)^d\dd Q_\eta(w)
                       \qquad (|z|\le4a).
\]
Use the good subset specified in the proof, on which this function
is uniformly strictly convex with a unique minimum at
$|z_\eta|<3a$. Write $B_\eta=D^2\varphi_\eta(z_\eta)$.
On this subset normalize the finite measure
\begin{equation}\label{minmeasure}
       \frac{\omega(z_\eta)}{\sqrt{\det B_\eta}}
                        \,\nroot_\kap(\dd\eta)
\end{equation}
to a probability. Move the sampled loop to $T_{z_\eta}\eta$,
decorate it with an independent heavy sphere as in \eqref{joint},
and denote its actual quantum length by $\widehat\ell_{\gamma,L}$.
We minimize the integral against $Q_\eta$ before sampling the field.

\begin{proposition}[Weight of a Smooth Stationary Line]\label{minlaw}
We have $\widehat\ell_{\gamma,L}\to l_0$ in probability.
For every continuous bounded test $b$ supported sufficiently close
to $L$ and every $l_\gamma\to l_0$,
\begin{equation}\label{profile}
 p_\gamma(l_\gamma)\E[b(\eta)\mid\ell_\gamma=l_\gamma]
      =J_L\,b(L)\,\PP\{\widehat\ell_{\gamma,L}\le l_\gamma\}+o(1).
\end{equation}
In particular the local contribution to the density cannot exceed
$J_L+o(1)$ for tests between zero and one. In the coordinate
$x=\gamma^{-1}\log(l_\gamma/l_0)$ the distribution functions on
the right have a common Lipschitz bound.

Suppose $l_0$ is interior and $\mathcal B_{l_0}=\{L\}$. Write
$C=\mathcal C_{l_0}^{\rm reg}$ as a measure on loops.
The set of all limiting laws obtainable by choosing deterministic
$l_\gamma\to l_0$ is exactly
\begin{equation}\label{range}
      \left\{\frac{C+tJ_L\delta_L}{C(1)+tJ_L}:0\le t\le1\right\}.
\end{equation}
At the fixed value $l_\gamma=l_0$, it suffices to determine the
limit of the one number $\PP\{\widehat\ell_{\gamma,L}\le l_0\}$.
\end{proposition}

\begin{proof}
\lead{The two coordinates.}
In angle and offset the motion sends a line $(\theta,s)$ to
\[
          (\theta+z_1,s+z_2\cos(\theta-\theta_0)).
\]
Thus $T_z^{-1}L$ has coordinates
$(\theta_0-z_1,s_0-z_2\cos z_1)$, with absolute Jacobian
$\cos z_1$ near zero. At its crossing of $L$ the Hessian of
$\log F$ with respect to motion parameters has determinant
$(\cos z_1)^2\det H/l_0^2$. The gradient of $F$ vanishes at
$L$, so no second derivatives of the coordinate change enter.

Choose $a$ small and then $U$ sufficiently narrow that all motions
under consideration keep the loops strictly separating and away
from the finite poles. All base loops hit a fixed disk.
For each line $L'$ in $\ol U$ the map $z\mapsto\log F(T_zL')$
has Hessian between $2cI$ and $C_1 I/2$ on $|z|\le4a$, and
takes its minimum at the unique solution of $T_zL'=L$ with
$|z|<2a$. This follows by continuity and the coordinate formula.
Require \eqref{frost} with $\beta>\max a_j$, the bounds
$c I\le D^2\varphi_\eta\le C_1 I$ on the same ball, a minimizer
in $|z|<3a$, and $1/2\le e^{\varphi_\eta}/l_0\le 2$ there,
decreasing $a$ and narrowing $U$ if needed. These define the good
subset. Failure has exponentially small mass. Indeed the proof
of \eqref{c1} gives convergence even in $C^2$ for this motion
along every sequence approaching the arclength graph with the
common ball bound. In a chart at infinity each first and second
parameter derivative of the motion vanishes at the fixed root,
so the second derivatives of the integrand are still bounded by
$Cr^{-a_\infty}$. Use Lemma~\ref{good} and compactness.
Minimizers and their Hessians then converge along such sequences.

Proposition~\ref{linelaw}, Lemma~\ref{good} and the two Jacobians
above give the limiting mass in \eqref{minmeasure} as
\[
 \frac1{4\pi}\int \frac{l_0\omega(z)}{\cos z_1\sqrt{\det H}}
                   \cos z_1\dd^2 z
        =\frac{l_0}{4\pi\sqrt{\det H}} .
\]
There is no boundary term from $U$ since every limiting base line
with nonzero weight lies in its interior. The weights are bounded.
The minimum values converge in probability to $\log l_0$ under
this normalized sampling. Lemmas~\ref{gamma} and \ref{noise} give
the asserted convergence of $\widehat\ell_{\gamma,L}$. Its scaled
logarithm is the sum of a variable from the loop and centered
field with the independent $V_\gamma$. The common bound on
$q_\gamma$ proves the Lipschitz assertion.

\lead{Averaging in polar coordinates.}
Use \eqref{kernel} with $P=1$ and first integrate against the
unnormalized rooted measure. Average over the individual isometries
$T_z$ with density $\omega$. For a sufficiently small support
of $b$ all contributing base loops lie in $U$, by compactness
of the parameter support. The cost of discarding failures is
$O(\gamma^{-1}e^{-c'/\kap})$. Work along a good sequence
approaching the arclength graph and write $y_\gamma=\log l_\gamma$.
As in Lemma~\ref{average}, use the clipped error and introduce
polar coordinates $z=z_\eta+r e$ with $|e|=1$. Along each ray set
\[
 v=(y_\gamma-\varphi_\eta(z))/\gamma,\qquad
 u_\eta=(y_\gamma-\varphi_\eta(z_\eta))/\gamma .
\]
The upper endpoint of $v$ is $u_\eta$. The lower endpoint at
$|z|=4a$ tends to $-\infty$ uniformly in direction by the
Hessian bound and $|z_\eta|<3a$. After substitution the factor
multiplying $\E_{\rm c}q_\gamma(v-\xi_{T_z\eta})$ is
\[
    \omega(z)b(T_z\eta)\,\frac{r}{\partial_r\varphi_\eta(z)} .
\]
This is bounded by uniform convexity. For fixed $v$ belonging
to the ray image, $r\to0$ since the minimum tends to $\log l_0$.
The factor differs by $o(1)$ from
$\omega(z_\eta)b(L)/(e^TB_\eta e)$ by $C^2$ convergence.
By Lemma~\ref{noise} we may likewise replace the error by
$\xi_{T_{z_\eta}\eta}$. Both integrands have the bound
$C_2/(1+v^2)$ as in \eqref{matrix}. Apply dominated convergence to
the difference, keeping the same indicator $v\le u_\eta$ in
both expressions. No limit of $u_\eta$ is needed.

Integration in angle gives $2\pi/\sqrt{\det B_\eta}$ by
diagonalizing the matrix. Integration in $v$ up to $u_\eta$
now gives precisely the probability of a length at most
$l_\gamma$ on the moved loop, up to the clipping error of
Lemma~\ref{noise}. All resulting terms are bounded. Thus the same
coupling and subsequence argument as in Section~\ref{limit}
allows integration over the good base loops. At the boundary
of $U$ all limiting weights vanish. Using \eqref{minmeasure}
and dividing by $l_\gamma$ and the separating mass, the constant is
\[
    \frac{2\pi}{l_0}\,\frac{2\pi}{|A-B|}\,
               \frac{l_0}{4\pi\sqrt{\det H}}=J_L .
\]
This proves \eqref{profile}.

If $L$ is the only nonregular line, a cutoff equal to one near
$L$ separates \eqref{profile} from the regular contribution
of Corollary~\ref{atoms}. No regular line at this level lies near
$L$ by strict minimality. Thus every subsequential limit has
the form \eqref{range}. Conversely for any fixed $0<t<1$ take the
$t$-quantile of $\widehat\ell_{\gamma,L}$ as $l_\gamma$.
The independent area gives a continuous strictly positive density
and concentration gives $l_\gamma\to l_0$. This realizes $t$.
For $t=0,1$ take a diagonal sequence of quantiles tending to the
corresponding endpoint, slowly enough that $l_\gamma\to l_0$.
\end{proof}

For finitely many such minima at the same interior level and no
other nonregular lines, the numerators in \eqref{profile} add to
the regular contribution by disjoint cutoffs. All the probabilities
must be evaluated at the \emph{same} prescribed length. One cannot
choose the quantiles independently.

\subsection{Removing the Sphere from the Remaining Probability}
Under the normalized law \eqref{minmeasure} put
\[
 D_{\gamma,L}=\frac{\varphi_\eta(z_\eta)-\log l_0}{\gamma},
 \qquad \nu_L=h\,s_L^g/l_0 .
\]
This displacement involves the loop alone. Let $\mathcal H_g$ be
the round-mean-zero Cameron--Martin space with squared norm
$(2\pi)^{-1}\int|\nabla_g v|^2\dd A_g$. Define $u\in\mathcal H_g$
and an operator $K$ there by
\[
 \langle u,v\rangle=\int v\dd(\nu_L-\mu),\qquad
 \langle Kv,w\rangle=\int vw\dd\mu-\int v\dd\mu\int w\dd\mu .
\]
The expressions extend from smooth functions by finite Green
energy and the Sobolev inequality, respectively.

\Needspace{12\baselineskip}
\begin{cor}[A Scalar Test Involving Only the Loop]\label{scalar}
Let $\Phi$ be the standard normal distribution function and put
\[
 \sigma_L^2=\frac1{4\delta}
          +\frac14\langle u,(I+\delta K)^{-1}u\rangle .
\]
Then
\begin{equation}\label{cdf}
 \sup_{x\in\R}\left|
 \PP\{\widehat\ell_{\gamma,L}\le l_0 e^{\gamma x}\}
       -\E\Phi\left(\frac{x-D_{\gamma,L}}{\sigma_L}\right)
                                      \right|\longrightarrow0 .
\end{equation}
In particular if the displacement converges in law to a variable
symmetric about zero, the coefficient $t$ for exact $l_0$ in \eqref{range}
is $1/2$. This is a sufficient condition. We have not established
this symmetry for SLE.
\end{cor}

\begin{proof}
We record the centered Gaussian limit needed here to specify its
normalization. Let $\mathcal W$ be the isonormal process on
$\mathcal H_g$ representing the GFF, with
$X(\nu_L)-X(\mu)=\mathcal W(u)$. Use $U=X(\mu)$ and
$Y=\int{:}X^2{:}\dd\mu$. The latter is the second Gaussian chaos
obtained by smoothing. Its variance is $2\int G^2\dd\mu^{\otimes2}$,
finite by the ball bound. The mixed covariance estimate of
Lemma~\ref{noise} proves the $L^2$ convergence. Moreover
\[
 Z_\gamma=1+\gamma U+\tfrac12\gamma^2Y+O_{L^2}(\gamma^3).
\]
Indeed the squared error integrates the Taylor remainder after
degree two of $\exp(\gamma^2G)$, by orthogonality of Wick powers.
The logarithm expansion in probability and Lemma~\ref{gamma}
therefore give
\[
 W_\gamma\longrightarrow\exp\{-\tfrac\delta2(Y-U^2)\}
                              \qquad\text{in } L^1(\PP_X).
\]
For clarity, in a smooth orthonormal basis the coefficients of
$Y$ as a Wick quadratic form are $\int e_i e_j\dd\mu$.
This follows by pairing with
$\mathcal W(e_i)\mathcal W(e_j)-\delta_{ij}$ and using the
Gaussian product formula. Thus $Y-U^2+\E U^2$ is the centered
quadratic form of $K$, which is Hilbert--Schmidt by its finite
variance. The operator is nonnegative by Cauchy--Schwarz.

In an eigenbasis with eigenvalues $\lambda_i\ge0$, this form is
the $L^2$ sum of $\lambda_i(Z_i^2-1)$ for independent standard
normals $Z_i$. For every $p>1$ the exponential of $-\delta/2$
times its first $n$ terms has $p$-th moment
\[
       \prod_{i\le n}\left(\frac{e^{p\delta\lambda_i}}
                                {1+p\delta\lambda_i}\right)^{1/2},
\]
bounded uniformly since $\sum\lambda_i^2<\infty$. Hence the
normalized limiting tilt makes the coordinates independent
centered Gaussians of variances $(1+\delta\lambda_i)^{-1}$,
by finite-dimensional integration and passage to the limit.
The same formula for linear combinations follows by $L^2$
approximation. In particular the centered field laws converge
in total variation to this tilt.

Under \eqref{minmeasure} the moved measures converge in probability
to $s_L^g$ and obey the common power bound. By Lemma~\ref{noise}
and its linear expansion,
\[
 \gamma^{-1}\log(\widehat\ell_{\gamma,L}/l_0)
    = D_{\gamma,L}+\tfrac12\mathcal W(u)+V_\gamma+o_{\PP}(1).
\]
Here the last two named variables are independent of the sampled
loop. Their sum converges to a centered Gaussian of variance
$\sigma_L^2$. Its distribution functions converge uniformly by
continuity of the limit. Averaging this uniform approximation
over any displacements preserves the error. For the remainder
use upper and lower shifts by a fixed $\epsilon>0$, then send
$\epsilon$ to zero using the bounded Gaussian density.
This proves \eqref{cdf}. Symmetry and $\Phi(x)+\Phi(-x)=1$
give the last assertion.
\end{proof}

\Needspace{13\baselineskip}
\subsection{An Interior Jump on a Marked Sphere}
\begin{proposition}[Failure of a Common Moving Limit]\label{rectangle}
Put four equal charges $\chi\in(1,2)$ at $(\pm1,\pm2)$, leave
the root uncharged and take $A=(0,R), B=(0,-R)$ for sufficiently
large $R$. Let $l_0$ be the length of the oriented horizontal
axis $L_0$ with the upper half-plane on its left. Then
$l_-<l_0<l_+$, and there are two sequences of prescribed lengths
tending to $l_0$, at a common sequence of noise levels tending
to zero, with distinct limiting conditional laws.
\end{proposition}
\begin{proof}
The classical density has both reflection symmetries by uniqueness
of the minimum in \eqref{classical}. In coordinates $y=mx+b$
near $L_0$, reflection in the vertical axis gives evenness in
$m$, and horizontal reflection with $m=0$ gives evenness in $b$.
Thus $L_0$ is stationary. It is strictly separating and avoids
the marks. The Hessian in this chart is positive definite by
\eqref{uniformconv} at the stationary point, hence so is
$H_0=\nabla^2_{\theta,s}F(L_0)$. Nearby small nonzero parallel
offsets have greater length. On the other hand
$F(\pi/2,R/2)\to0$ as $R\to\infty$ by the tail bound.
The metric is fixed as $R$ varies. Choose and fix a large $R$.

Take a continuous loop cutoff $b_0$ equal to one near $L_0$
and supported close enough that every other line in its support
has greater length. The local level integral vanishes just below
$l_0$. Just above it,
\begin{equation}\label{jump}
 \lim_{e\downarrow0}\mathcal C_{l_0+e}(b_0)
             =\frac{2\pi}{2|A-B|\sqrt{\det H_0}}>0 .
\end{equation}
Indeed in polar coordinates about $(\pi/2,0)$ the derivative in
radial distance $r$ is $r v^TH_0v+o(r)$ uniformly in the unit
direction $v$. Each direction has a unique small positive solution
at level $l_0+e$ and $r/F_r$ tends uniformly to $(v^TH_0v)^{-1}$.
Integrating in angle and diagonalizing the positive matrix gives
\eqref{jump}. The cutoff can be chosen inside this polar chart,
using the topology on the embedded compact line family.

Choose regular $l_j^\pm\to l_0$ from above and below respectively.
By Proposition~\ref{bounded} the normalized classical expectation
of $b_0$ stays bounded below by a positive constant from above
and is zero from below. At each $j$ apply Theorem~\ref{main} at
the two fixed regular levels and choose one $\gamma_j<1/j$ making
both conditional expectation errors less than $1/j$.
Proposition~\ref{support} gives subsequential joint compactness of
the two sequences of laws. Any common convergent subsequence has
different limits, as detected by $b_0$. In particular the limit
for $l_\gamma\equiv l_0$ cannot simultaneously describe every
approach to $l_0$. The argument does not decide that fixed-level
limit.
\end{proof}

\subsection{Why Two Simpler Arguments Fail}
\lead{A limiting density does not determine an exact posterior.}
Let $S$ be uniform on $[-1,1]$ and $J$ an independent fair sign.
Add independent noise $\gamma V_\gamma$ from \eqref{gauss}
to the log reading $S+\gamma a J\sin(S/\gamma)$, $0<a<1$.
The limiting reading is uniform and independent of $J$.
The perturbation is uniformly $O(\gamma)$ and does not change
any LDP shared with the unperturbed variables. At log reading
zero, the density conditional on $J=j$ tends to
\[
           \frac12\int_\R q(v+aj\sin v)\dd v .
\]
Indeed put $S=\gamma v$ and use \eqref{envelope} and evenness
of the limiting Gaussian. At $a=0$ the derivative of this integral
including the factor $1/2$ is
$-(j/2)\int q(v)\cos v\dd v=-(j/2)e^{-1/(8\delta)}$.
Hence for small positive $a$ the posterior sign is biased.
The scaled error oscillates on the very scale at which the
density is sampled. Lemma~\ref{noise} rules out this mechanism.

\lead{A tangency can alter the area law.}
With the same $S,V_\gamma$, use log reading $S^2+\gamma V_\gamma$.
At zero the density is asymptotic to
$\gamma^{-1/2}\int_\R q(-u^2)\dd u/2$ by $S=\sqrt\gamma u$.
Under the conditional law, $V_\gamma=-u^2$ with limiting
$u$-density proportional to $q(-u^2)$. The resulting area
fluctuation is one-sided. Both limits follow from
\eqref{envelope}. This example is a local scalar model.
It shows why one needs more than regular-level arguments at a
critical perimeter. It does not assert such a singularity for
any particular marked sphere.

\subsection{Limits of the Result}
We have identified the circle weights on every regular interior
level. At an exceptional interior level the remaining choices
in \eqref{residue} are the total weight of the regular part and the
individual atomic weights. For a smooth strictly separating minimum,
\eqref{profile} reduces its contribution to a probability under
\eqref{minmeasure}. The minimum of the mean length tends to the
correct value. Equation~\eqref{cdf} removes the field, leaving
the asymptotic expectation of a single function of the scaled
displacement of that minimum. Proposition~\ref{rectangle} concerns moving targets. Even in that example the weights with the
perimeter held exactly at $l_0$ remain open. Lengths outside the classical interval involve positive
cost and need not select circles. The law here fixes the root
and conditions on two sides. No change to a normalized welding
ensemble or a random quantum root is implicit in the conclusions.

\Needspace{12\baselineskip}
\begingroup
\raggedright

\endgroup

\begin{thebibliography}{99}
\label{refs}
\setlength{\itemsep}{4pt}\setlength{\parsep}{0pt}
\bibitem{ap} O. Abuzaid and E. Peltola.
\emph{Large deviations of SLE(0+) variants in the capacity parameterization}.
\arx{2503.02795v3}.
\bibitem{ahs} M. Ang, N. Holden and X. Sun.
\emph{The SLE loop via conformal welding of quantum disks}.
\href{https://doi.org/10.1214/23-EJP914}{Electron. J. Probab. 28 (2023), article 30}.
\arx{2205.05074v2}.
\bibitem{ars} M. Ang, G. R\'emy and X. Sun.
\emph{FZZ formula of boundary Liouville CFT via conformal welding}.
\arx{2104.09478v3}.
\bibitem{nelson} D. Bakry, F. Bolley and I. Gentil.
\emph{Dimension dependent hypercontractivity for Gaussian kernels}.
\arx{1003.5072v1}.
\bibitem{ben} S. Benoist. \emph{Natural parametrization of SLE:
the Gaussian free field point of view}. \arx{1708.03801v1}.
\bibitem{ft} Y. Fan and Z. Tu.
\emph{Large Deviations for Quantum Disks and the SLE Loop Measure}.
\href{https://hexagonmath.org/2612.06959v3}{Hexagon 2612.06959v3},
\href{https://hexagonmath.org/src/2612.06959v3/files}{versioned source}.
\bibitem{hughes} L. Hughes. \emph{Large deviations for
$\mathrm{SLE}_\kap$ loops via conformal welding of quantum discs}.
\arx{2612.37260v1}.
\bibitem{lrv} H. Lacoin, R. Rhodes and V. Vargas.
\emph{The semiclassical limit of Liouville conformal field theory}.
\href{https://doi.org/10.5802/afst.1713}{Ann. Fac. Sci. Toulouse
Math. 31 (2022), 1031--1083}. \arx{1903.08883v1}.
\bibitem{lr} G. F. Lawler and M. A. Rezaei.
\emph{Minkowski content and natural parameterization for the
Schramm--Loewner evolution}. \arx{1211.4146v2}.
\bibitem{ps} E. Powell and A. Sep\'ulveda.
\emph{An elementary approach to quantum length of SLE}. \arx{2403.03902v2}.
\bibitem{remy} G. R\'emy.
\emph{The Fyodorov--Bouchaud formula and Liouville conformal field theory}.
\arx{1710.06897v3}.
\bibitem{wang} Y. Wang. \emph{Equivalent descriptions of the
Loewner energy}. \arx{1802.01999v3}.
\bibitem{fixed} D. Wu. \emph{Rooted SLE Loops and Quantum Spheres
with Fixed Heavy Marks}. \href{https://hexagonmath.org/2612.12233v1}{Hexagon 2612.12233v1} (2026).
\bibitem{seam} D. Wu. \emph{Quantum Boundary Length for Rooted SLE
Cuts of a Marked Sphere}. \href{https://hexagonmath.org/2612.12267v1}{Hexagon 2612.12267v1} (2026).
\bibitem{rooted} D. Wu. \emph{Natural Time and Perimeter Laws for
Rooted SLE on a Liouville Sphere}. \href{https://hexagonmath.org/2612.12282v1}{Hexagon 2612.12282v1} (2026).
\bibitem{zhan} D. Zhan. \emph{SLE loop measures}.
Probab. Theory Related Fields 179 (2021), 345--406.
Numbering from \arx{1702.08026v4}.
\end{thebibliography}
\end{document}